\documentclass[12pt]{amsart}
\usepackage[letterpaper,textwidth=425pt,textheight=648pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage{array,booktabs}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns.meta}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An injection for Stanley's inequality}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\makeatletter
\g@addto@macro\th@plain{\thm@headpunct{\mdseries.}}
\g@addto@macro\th@definition{\thm@headpunct{\mdseries.}}
\g@addto@macro\th@remark{\thm@headpunct{\mdseries.}}
\makeatother
\numberwithin{equation}{section}
\newcommand{\EP}{\mathcal E}            
\newcommand{\shp}{\#\mathrm P}          
\newcommand{\blank}{\square}            
\newcommand{\Pb}{P^{\blank}}            
\newcommand{\df}{\delta}                
\newcommand{\sw}{\sigma}                
\newcommand{\tr}{\tau}                  
\newcommand{\Wa}{G}                     
\newcommand{\Wb}{H}                     
\newcommand{\Mf}{\widehat M}            
\newcommand{\half}{\tfrac12}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}

\makeatletter
\def\ssw@stop{\ssw@stop}
\def\ssw@add#1{\toks@\expandafter{\the\toks@#1}}
\def\ssw@loop#1#2#3{%
  \ifx#1\ssw@stop\else
    \expandafter\ssw@add\expandafter{\ssw@pend}%
    \def\ssw@pend{#1{#2}{#3}}\let\ssw@kind#1%
    \expandafter\ssw@loop
  \fi}
\def\ssw@strip{%
  \begingroup
  \pgfsyssoftpath@getcurrentpath\ssw@path
  \toks@{}\let\ssw@pend\pgfutil@empty\let\ssw@kind\relax
  \expandafter\ssw@loop\ssw@path\ssw@stop{}{}%
  \ifx\ssw@kind\pgfsyssoftpath@movetotoken\else
    \expandafter\ssw@add\expandafter{\ssw@pend}%
  \fi
  \edef\ssw@path{\the\toks@}%
  \pgfsyssoftpath@setcurrentpath\ssw@path
  \endgroup}
\let\ssw@invoke\pgfsyssoftpath@invokecurrentpath
\def\pgfsyssoftpath@invokecurrentpath{\ssw@strip\ssw@invoke}
\makeatother

\tikzset{
  tile/.style={draw=black,line width=0.5pt,fill=white,minimum width=6mm,
    minimum height=6mm,inner sep=0pt,outer sep=0pt,rounded corners=0.7pt,
    text height=1.4ex,text depth=0.3ex,font=\normalsize},
  mtile/.style={tile,fill=black!22,line width=1pt},
  btile/.style={tile,densely dashed},
  forced/.style={double,double distance=1pt,minimum width=5.2mm,minimum height=5.2mm},
  hatch/.style={pattern={Lines[angle=45,distance=3.2pt,line width=0.5pt]},pattern color=black!60},
  dots/.style={pattern={Dots[distance=3.4pt,radius=0.5pt]}},
  lab/.style={text height=1.4ex,text depth=0.3ex,inner sep=1pt},
  pinhead/.style={draw=black,line width=1pt,fill=black!22,circle,inner sep=0pt,
    minimum size=4.6mm,text height=1.4ex,text depth=0.3ex},
  flow/.style={-{Stealth[length=5.5pt,width=4.5pt]},line width=0.6pt},
}

\title{An injection for Stanley's inequality}
\author{Boon Suan Ho}
\date{December 18, 2026}

\begin{document}
\begin{abstract}
We give an explicit injection that proves Stanley's log-concavity
inequality for linear extensions of a finite poset, and whose image can
be recognized in polynomial time. 
Thus the defect of the inequality is
in~$\shp$, which disproves a conjecture of Pak. We also describe the
pairs outside the image of the injection in terms of the two linear
extensions alone.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
Let $P$ be a finite partially ordered set with $n$~elements, and fix an
element~$x$ of~$P$. Suppose that we write down all the elements of~$P$ in
a row, one after another, in such a way that smaller elements always come
before larger ones. In how many of these rows does $x$ stand in
position~$k$? Call this number~$a_k$. In~1981 Stanley~\cite{S} proved that
\begin{equation}\label{eq:stanley}
   a_k^2\ \ge\ a_{k-1}\,a_{k+1}\qquad\text{for }1<k<n .
\end{equation}
In other words, the sequence $a_1,\dots,a_n$ is \emph{log-concave}. (For
positive terms this means that the logarithm of each term is at least the
average of the logarithms of its two neighbors.)

Both sides of~\eqref{eq:stanley} count something. The left side is the
number of pairs of rows in which $x$ stands in position~$k$ both times.
The right side is the number of pairs in which $x$ stands in
position~$k-1$ in the first row and in position~$k+1$ in the second. An
inequality between two numbers of this kind makes us hope for a proof by
\emph{injection}: an explicit one-to-one map that sends every pair of the
second kind to a pair of the first kind. Stanley's proof is of a
different nature. It expresses the numbers~$a_k$ as mixed volumes of
convex polytopes and then appeals to the Aleksandrov--Fenchel
inequalities of convex geometry. Once the inequality is known, some
injection must exist, because the numbers allow it. But whether an
injection can be written down explicitly for every poset has remained
open; Chan, Pak, and Panova call this ``a major open
problem''~\cite[Section~1.4]{CPP}. In this paper we construct such an
injection.

\subsection{Why the obvious injection fails}
There is an obvious thing to try. Take a pair of rows of the second kind.
In the first row, let $x$ change places with its right neighbor. In the
second row, let $x$ change places with its left neighbor. Now $x$ stands
in position~$k$ in both rows, and the step can be undone. We call this
step the \emph{slide}.

The trouble is that the new rows need not respect the order.
Figure~\ref{fig:slide} shows this for the poset on the five elements
$a,x,y,b,c$ whose only relations are $a<x<y$. In the first row, $x$ has to
jump over the larger element~$y$; in the second row, it has to jump over
the smaller element~$a$. Both jumps are forbidden. The slide works when
the two neighbors in question are incomparable with~$x$, and it fails
otherwise. The whole difficulty is to repair the slide when it fails, and
to do this in a way that can still be undone.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \node[tile]  at (-1.320,0.000) {$a$};
  \node[mtile]  at (-0.660,0.000) {$x$};
  \node[tile]  at (0.000,0.000) {$y$};
  \node[tile]  at (0.660,0.000) {$b$};
  \node[tile]  at (1.320,0.000) {$c$};
  \node[tile]  at (-1.320,-0.720) {$b$};
  \node[tile]  at (-0.660,-0.720) {$c$};
  \node[tile]  at (0.000,-0.720) {$a$};
  \node[mtile]  at (0.660,-0.720) {$x$};
  \node[tile]  at (1.320,-0.720) {$y$};
  \node[tile]  at (5.080,0.000) {$a$};
  \node[tile,forced]  at (5.740,0.000) {$y$};
  \node[mtile]  at (6.400,0.000) {$x$};
  \node[tile]  at (7.060,0.000) {$b$};
  \node[tile]  at (7.720,0.000) {$c$};
  \node[tile]  at (5.080,-0.720) {$b$};
  \node[tile]  at (5.740,-0.720) {$c$};
  \node[mtile]  at (6.400,-0.720) {$x$};
  \node[tile,forced]  at (7.060,-0.720) {$a$};
  \node[tile]  at (7.720,-0.720) {$y$};
  \draw[flow] (2.05,-0.36)--(4.35,-0.36) node[midway,above=1pt,font=\small] {slide $x$};
  \node[left,font=\small] at (-1.75,0) {$\Wa$};
  \node[left,font=\small] at (-1.75,-0.72) {$\Wb$};
  \node[right,font=\small] at (8.15,0) {violates $x<y$};
  \node[right,font=\small] at (8.15,-0.72) {violates $a<x$};
\end{tikzpicture}
\caption{The slide fails. Here $a<x<y$, and $b$ and~$c$ are incomparable
with everything. In~$\Wa$ the letter~$x$ is in position~$2$, in~$\Wb$ it
is in position~$4$. Sliding $x$ to position~$3$ puts it on the wrong side
of~$y$ in the first row and on the wrong side of~$a$ in the second. The
two letters with a double border are out of order with~$x$.}
\label{fig:slide}
\end{figure}

\subsection{Definitions}
A \emph{poset} is a finite set~$P$ together with a relation~$<$ on~$P$
that is irreflexive and transitive. As usual, $u\le v$ means that $u<v$
or $u=v$. Two different elements $u$ and~$v$ of~$P$ are
\emph{comparable} if $u<v$ or $v<u$, and \emph{incomparable} otherwise.
A relation $u<v$ is a \emph{cover}, written $u\lessdot v$, if no element
lies strictly between $u$ and~$v$. We always write $n$ for the number of
elements of~$P$.

A \emph{linear extension} of~$P$ is a word $w_1w_2\dots w_n$ in which
every element of~$P$ occurs exactly once, and in which $u$ occurs to the
left of~$v$ whenever $u<v$. When we think of the elements of~$P$ as
entries of words, we call them \emph{letters}; the letter~$w_m$ is in
\emph{position}~$m$. The linear extensions are the ``rows'' of the first
paragraph.

Fix an element~$x$ of~$P$. For $1\le k\le n$ we let $\EP_k$ be the set of
linear extensions of~$P$ in which $x$ is in position~$k$, and we put
$a_k=|\EP_k|$.

\begin{example}[The running example]\label{ex:running}
Throughout the paper we illustrate the constructions with the poset
of Figures \ref{fig:slide} and~\ref{fig:example}: Its elements are
$a,x,y,b,c$, and its only relations are $a<x$, $x<y$, and $a<y$. It has
$20$ linear extensions. In a linear extension with $x$ in position~$k$,
the letter~$a$ takes one of the $k-1$ positions before~$x$, the
letter~$y$ takes one of the $5-k$ positions after~$x$, and $b$ and~$c$
fill the two remaining positions in one of two ways. So
$a_k=2(k-1)(5-k)$, as shown in Figure~\ref{fig:example}. For $k=3$,
inequality~\eqref{eq:stanley} reads $64\ge 36$.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \draw[line width=0.6pt] (0,0)--(0,2.0);
  \fill (0.00,0.00) circle (2.2pt);
  \node[left=3pt,lab] at (0.00,0.00) {$a$};
  \fill (0.00,1.00) circle (2.2pt);
  \node[left=3pt,lab] at (0.00,1.00) {$x$};
  \fill (0.00,2.00) circle (2.2pt);
  \node[left=3pt,lab] at (0.00,2.00) {$y$};
  \fill (1.10,0.00) circle (2.2pt);
  \node[above=3pt,lab] at (1.10,0.00) {$b$};
  \fill (2.00,0.00) circle (2.2pt);
  \node[above=3pt,lab] at (2.00,0.00) {$c$};
  \draw[line width=0.6pt] (5.40,0)--(10.20,0);
  \draw[line width=0.6pt] (5.40,0)--(5.40,2.35);
  \draw[line width=0.5pt] (5.40,0.000)--(5.31,0.000);
  \node[left=2pt,font=\footnotesize] at (5.35,0.000) {$0$};
  \draw[line width=0.5pt] (5.40,1.000)--(5.31,1.000);
  \node[left=2pt,font=\footnotesize] at (5.35,1.000) {$4$};
  \draw[line width=0.5pt] (5.40,2.000)--(5.31,2.000);
  \node[left=2pt,font=\footnotesize] at (5.35,2.000) {$8$};
  \node[above,font=\small] at (5.40,2.35) {$a_k$};
  \node[above=1pt] at (5.875,0.000) {$0$};
  \node[below=2pt] at (5.875,0) {$1$};
  \filldraw[fill=black!10,line width=0.6pt] (6.565,0) rectangle (7.085,1.500);
  \node[above=1pt] at (6.825,1.500) {$6$};
  \node[below=2pt] at (6.825,0) {$2$};
  \filldraw[fill=black!10,line width=0.6pt] (7.515,0) rectangle (8.035,2.000);
  \node[above=1pt] at (7.775,2.000) {$8$};
  \node[below=2pt] at (7.775,0) {$3$};
  \filldraw[fill=black!10,line width=0.6pt] (8.465,0) rectangle (8.985,1.500);
  \node[above=1pt] at (8.725,1.500) {$6$};
  \node[below=2pt] at (8.725,0) {$4$};
  \node[above=1pt] at (9.675,0.000) {$0$};
  \node[below=2pt] at (9.675,0) {$5$};
  \node[font=\small] at (7.78,-0.85) {position $k$ of $x$};
  \node[font=\small] at (1.0,-0.85) {the poset $P$};
\end{tikzpicture}
\caption{The running example. Left: the poset, drawn with larger
elements higher up. The elements $b$ and~$c$ are incomparable with
everything. Right: the number~$a_k$ of linear extensions with $x$ in
position~$k$.}
\label{fig:example}
\end{figure}

\subsection{Results}
We first restate the theorem that this paper is about.

\begin{theorem}[Stanley's inequality~\cite{S}]\label{thm:stanley}
Let $x$ be an element of a poset~$P$ with $n$~elements, and let $a_k$ be
the number of linear extensions of~$P$ in which $x$ is in position~$k$.
Then $a_k^2\ge a_{k-1}a_{k+1}$ for $1<k<n$.
\end{theorem}

Our main result is the injection.

\begin{theorem}[The injection]\label{thm:main}
Let $x$ be an element of a poset~$P$ with $n$~elements, and let $1<k<n$.
There is an explicit injection
\[
   \Phi\colon\ \EP_{k-1}\times\EP_{k+1}\ \longrightarrow\ \EP_k\times\EP_k
\]
with the following two properties.
\begin{enumerate}
\item[(a)] The pair $\Phi(\Wa,\Wb)$ can be computed from $(\Wa,\Wb)$ in
time polynomial in~$n$.
\item[(b)] Given a pair in $\EP_k\times\EP_k$, one can decide in time
polynomial in~$n$ whether it lies in the image of~$\Phi$, and if it
does, find its preimage.
\end{enumerate}
In particular, Theorem~\ref{thm:stanley} follows.
\end{theorem}

Given Theorem~\ref{thm:stanley}, the content of
Theorem~\ref{thm:main} lies in the word ``explicit'' and in the
properties (a) and~(b).

The map~$\Phi$ is defined in Section~\ref{sec:main}. It is computed by
a procedure that we call the \emph{switch}. On the running example, with
$k=3$, it sends the $36$~pairs in $\EP_2\times\EP_4$ to $36$ of the
$64$~pairs in $\EP_3\times\EP_3$; Figure~\ref{fig:grid} shows which ones.

Property~(b) has a consequence in
computational complexity theory. Call the nonnegative integer
\[
   \df(P,x,k)\ =\ a_k^2-a_{k-1}a_{k+1}
\]
the \emph{defect} of Stanley's inequality. By Theorem~\ref{thm:main},
the defect is the number of pairs in $\EP_k\times\EP_k$ that are
\emph{missed} by~$\Phi$, that is, that do not lie in its image. So the
defect counts something. The class~$\shp$ makes this phrase precise.
A function from inputs (finite strings of bits) to nonnegative
integers belongs to~$\shp$ if there is an algorithm, called a
\emph{verifier}, with the following properties. The verifier is given an
input together with a second string of bits, the \emph{certificate},
whose length is a fixed polynomial in the length of the input. It runs in
polynomial time, and it accepts or rejects. For every input, the value
of the function is the number of certificates that the verifier accepts.
In short, the function counts certificates that can be checked quickly. For
example, the function $(P,x,k)\mapsto a_k$ is in~$\shp$: A certificate is
a word, and the verifier checks that it is a linear extension with $x$ in
position~$k$. Sums and products of functions in~$\shp$ are again
in~$\shp$ (for a product, a certificate is a pair of certificates), so
both sides of~\eqref{eq:stanley} are in~$\shp$. Differences are another
matter. There is no obvious way to turn certificates for two functions
into certificates for their difference, and a difference of two functions
in~$\shp$ is not expected to be in~$\shp$ in general, even when it is
never negative. Pak~\cite{P} argues that membership in~$\shp$ is the right
formal meaning of the phrase ``has a combinatorial interpretation,'' and
discusses many examples of both kinds.

\begin{corollary}[The defect counts something]\label{cor:sharpP}
The function $(P,x,k)\mapsto\df(P,x,k)$, defined for posets~$P$ with
$n$~elements, elements~$x$ of~$P$, and integers $1<k<n$, belongs
to~$\shp$.
\end{corollary}

Chan, Pak, and Panova asked whether this is so
\cite[Open Problem~9.3]{CPP}. Pak conjectured that it is not
\cite[Conjecture~6.3]{P}, and the conjecture is restated in the survey of
Chan and Pak \cite[Conjecture~9.2]{CP2}. Corollary~\ref{cor:sharpP}
answers the question and disproves the conjecture.

By Theorem~\ref{thm:main}, the defect is the number of pairs that are
missed by~$\Phi$. Which pairs are these? The test of
Theorem~\ref{thm:main}(b) decides this by running the switch. Our second
main result answers the question in terms of the two words alone.

\begin{theorem}[Which pairs are missed]\label{thm:missedintro}
Let $1<k<n$ and $(U,V)\in\EP_k\times\EP_k$. For a relation $u<v$ of~$P$, let
$L_{uv}$ be the set of letters that are to the left of~$v$ in~$U$ and to
the right of~$u$ in~$V$, and let $R_{uv}$ be the set of letters that are
to the right of~$v$ in~$U$ and to the left of~$u$ in~$V$. Then the pair
$(U,V)$ is missed by~$\Phi$ if and only if every set~$F$ of letters that
contains the first letter of~$U$ and the last letter of~$V$, but
not~$x$, has the following property: Some relation $u<v$ has exactly one
of its two letters in~$F$ and satisfies $|F\cap L_{uv}|\le|R_{uv}|$.
\end{theorem}

Note that the left side of the last inequality counts only letters
of~$F$, while the right side counts all letters of~$R_{uv}$.
Figure~\ref{fig:plot} shows the two sets as rectangles in a plot of the
letters. A single set~$F$ without the property of the theorem shows that
a pair lies in the image. In the running example with $k=3$, the theorem comes down to a
rule that can be read off the two words: The pair $(U,V)$ is missed if
and only if $U$ begins with~$a$ and $a$ is the left neighbor of~$x$
in~$V$, or $V$ ends with~$y$ and $y$ is the right neighbor of~$x$ in~$U$
(Example~\ref{ex:rule}). This is the pattern of Figure~\ref{fig:grid}.

Section~\ref{sec:missed} proves the theorem in a stronger form: Among the
sets of letters that do not contain~$x$, the set of letters that the
switch leaves unmarked is the largest one without this property
(Theorem~\ref{thm:largest}). It also gives a
certificate of the opposite kind, a small graph that shows that a pair
is missed (Theorem~\ref{thm:graph}), and a lower bound for the defect
(Theorem~\ref{thm:bound}).

The switch proves more than Theorem~\ref{thm:main}. It also gives a
short proof of the hard direction of the theorem of Shenfeld and van
Handel on the cases of equality (Theorem~\ref{thm:equality}) and an
injective proof of the rank inequality of Chan and Pak and of Virtanen
(Theorem~\ref{thm:rankinj}). Section~\ref{ss:new} says which parts of this
are new.

\subsection{The idea of the proof}\label{ss:idea}
The construction rests on three ideas. Figure~\ref{fig:diamond} on
page~\pageref{fig:diamond} shows all three at work in the running example.

\emph{Blanks.} We add one new letter, the \emph{blank}~$\blank$, which is
incomparable with every element of~$P$. Given
$(\Wa,\Wb)\in\EP_{k-1}\times\EP_{k+1}$, we write the word $\blank\Wa$
above the word~$\Wb\blank$. Both rows now have $n+1$ columns, and $x$ is
in column~$k$ of the top row and in column~$k+1$ of the bottom row.
Suppose that we can move the top blank to the right end and the bottom
blank to the left end \emph{without moving either copy of~$x$}. Then,
after the blanks are erased, $x$ is in position~$k$ in both words. So the
task becomes: Move the two blanks to the opposite ends, keep the two
copies of~$x$ where they are, keep both rows linear extensions, and do
all this reversibly.

\emph{Exchanging subwords.} Remove every letter except~$x$ from both
rows, and keep the removed letters of each row in their order. From the
top row this gives a word that begins with the blank; from the bottom row
it gives a word that ends with the blank.
Now put the first word into the empty columns of the bottom row and the
second word into the empty columns of the top row. The blanks are at the
opposite ends, as we wanted. This \emph{trial exchange} is the slide of
Figure~\ref{fig:slide} in disguise, with the two rows interchanged
(Remark~\ref{rem:slide}). So it can fail. But unlike the slide, it makes
sense when more letters are held in place: We may \emph{mark} any set of
letters, keep the marked letters in their columns, and exchange the two
subwords of unmarked letters. Each row still contains every letter
exactly once.

\emph{Forced marks.} If the trial exchange with the single mark~$x$
produces a row that is not a linear extension, then some relation $u<v$
is violated, and exactly one of $u$ and~$v$ is marked
(Lemma~\ref{lem:oneendpoint}). We mark the other one as well and try
again, starting from the original pair. We repeat this until both rows
are linear extensions. The main point is that \emph{a forced mark stays
forced}: If a letter has to be marked, then marking other letters first
does not remove the need to mark it. In Figure~\ref{fig:diamond} the
first trial forces both $a$ and~$y$. Whichever of the two is marked first,
the other is still forced in the next trial, and both orders end with the
marks $a$, $x$, and~$y$. Hence the final set of marks does
not depend on the order in which violations are treated. The same marks
are forced again when the procedure is applied to its own output. This
makes the procedure an involution on the set of all pairs of rows that
are linear extensions (with the blank) and in which $x$ is at least as
far to the left in the top row as in the bottom row.
An involution is one-to-one, and the injection of
Theorem~\ref{thm:main} is its restriction to the pairs of the form
$(\blank\Wa,\,\Wb\blank)$.

That a forced mark stays forced is proved with a coordinate system in
which an unmarked letter has length one and a marked letter has length
zero (Section~\ref{sec:proof}).

The same coordinates lead to Theorem~\ref{thm:missedintro}. In them, the
question whether a trial violates a relation $u<v$ becomes a comparison
of two counts of letters, and the two counts are taken in the sets
$L_{uv}$ and~$R_{uv}$, which do not depend on the marks
(Lemma~\ref{lem:rect}).

\subsection{What is new}\label{ss:new}
Stanley's inequality (Theorem~\ref{thm:stanley}), the characterization of
equality (Theorem~\ref{thm:equality}), and the rank inequality
(Theorem~\ref{thm:rank}) are known theorems. What we add is the
following.
\begin{itemize}
\item The injection of Theorem~\ref{thm:main}. As far as we know, it is
the first proof of Stanley's inequality for all finite posets by an
explicit injection. (For a special class of posets, an injection has been
known since~1980; see Section~\ref{ss:history}.)
\item The polynomial-time test for the image of the injection, and with
it Corollary~\ref{cor:sharpP}.
\item A criterion for the missed pairs in terms of the marks
(Proposition~\ref{prop:missed}), and a short proof of the hard direction
of the equality theorem of Shenfeld and van Handel.
\item The description of the missed pairs in terms of the two words
alone (Theorem~\ref{thm:missedintro}), the certificate for a miss
(Theorem~\ref{thm:graph}), and the lower bound for the defect
(Theorem~\ref{thm:bound}).
\item An injective proof of the rank inequality, again with a
polynomial-time test for the image (Theorem~\ref{thm:rankinj}).
\end{itemize}
The method has two ancestors, and we do not claim their ideas as new. The
idea of letting one exchange force further exchanges, until nothing more
is forced, is due to Daykin, Daykin, and Paterson~\cite{DDP}, and a
similar idea underlies the cell transfer of Lam and
Pylyavskyy~\cite{LP} for tableaux. The new ingredients here are the
exchange of whole subwords in place of single values, the blank, and the
argument that forced marks stay forced. Section~\ref{ss:ancestors}
describes the two earlier constructions and explains why the first of
these ingredients is needed for linear extensions.

\subsection{Earlier work}\label{ss:history}
Chung, Fishburn, and Graham~\cite{CFG} studied a conjecture of Rivest that
the sequence $a_1,\dots,a_n$ is unimodal, that is, that it first
increases and then decreases. They proved the stronger
inequality~\eqref{eq:stanley} for posets that can be covered by two
chains, by a one-to-one map between pairs of lattice paths, and they
conjectured it for all posets. Stanley~\cite{S} proved their conjecture.

Three years later Daykin, Daykin, and Paterson~\cite{DDP} proved the
analogous inequality for order-preserving maps into a chain, which need
not be one-to-one, by an explicit injection. They remarked that an
injection of their kind seemed unlikely to prove Stanley's theorem. Bir\'o
and Trotter~\cite{BT} gave a combinatorial proof of Stanley's inequality in
two special cases, namely when the elements that are incomparable
with~$x$ form a chain or a two-element antichain. Their proof rests on a
correlation inequality and does not construct an injection.

Shenfeld and van Handel~\cite{SvH} determined the cases of equality
in~\eqref{eq:stanley} by a geometric argument. Chan and Pak~\cite{CP1}
then gave a proof of Stanley's inequality, and of the equality cases,
that uses only linear algebra. Recently Virtanen~\cite{V} proved the
rank inequality that Chan and Pak had conjectured
\cite[Conjecture~10.4]{CP2}. It implies Stanley's inequality
\cite[Proposition~10.6]{CP2}. His proof couples random order ideals and
uses a correlation inequality of Fishburn; as he points out, it is not an
injection.

On the side of complexity, there is a negative result for a closely
related inequality. Stanley~\cite{S} also proved a generalized inequality,
in which the positions of some further elements are held fixed. Chan and
Pak~\cite{CP3} showed that its defect is not in~$\shp$ when two or more
further elements are fixed, unless a standard hypothesis of complexity
theory fails. Theorem~\ref{thm:stanley} is the case in which no further
element is fixed, and Corollary~\ref{cor:sharpP} settles this case. The
case of exactly one further element is open.
Section~\ref{ss:generalized} gives the statements and shows where the
switch breaks down.

\subsection{Outline}
Section~\ref{sec:switch} defines the trial exchange and the switch,
works through the running example, and states the properties of the
switch as the Switch Lemma (Theorem~\ref{thm:switch}).
Section~\ref{sec:proof} proves the Switch Lemma, using the coordinates
of Definition~\ref{def:coords}. Sections \ref{sec:main},
\ref{sec:equality}, and~\ref{sec:rank} use only the statement of the
Switch Lemma, so they can be read without Section~\ref{sec:proof}.
Section~\ref{sec:main} defines the injection~$\Phi$ and proves
Theorem~\ref{thm:main} and Corollary~\ref{cor:sharpP}.
Section~\ref{sec:equality} treats the cases of equality.
Section~\ref{sec:missed} describes the missed pairs and proves
Theorem~\ref{thm:missedintro}; it uses the coordinates once more
(Lemma~\ref{lem:rect}), so it depends on Sections \ref{sec:proof}
and~\ref{sec:main}. Section~\ref{sec:rank} proves the rank inequality
by an injection; it depends on Section~\ref{sec:main} only.
Section~\ref{sec:remarks} contains remarks and open questions.

\needspace{6\baselineskip}
\subsection{Notation}
The following symbols keep their meaning throughout the paper.
\begin{center}
\small
\begin{tabular}{@{}l@{\quad}p{0.66\textwidth}@{}}
\toprule
$P$, $n$, $x$, $k$ & a finite poset, its number of elements, a fixed
   element, a position\\
$\EP_k$, $a_k$ & the linear extensions of~$P$ with $x$ in position~$k$,
   and their number\\
$\df(P,x,k)$ & the defect $a_k^2-a_{k-1}a_{k+1}$\\
$\Wa$, $\Wb$; $U$, $V$ & linear extensions of~$P$; in Sections
   \ref{sec:main} to~\ref{sec:missed},
   $(\Wa,\Wb)\in\EP_{k-1}\times\EP_{k+1}$ and $(U,V)\in\EP_k\times\EP_k$\\
$\blank$, $\Pb$ & the blank, and the poset~$P$ with the blank added\\
$Q$ & the poset in the Switch Lemma (in the applications,
   $Q=\Pb$)\\
$A$, $B$ & the top row and the bottom row of a pair of rows of~$Q$\\
$A(v)$ & the column of the letter~$v$ in the row~$A$\\
$M$, $C$ & the current set of marks, and the final set\\
$\tr_M(A,B)=(A_M,B_M)$ & the trial exchange with marks~$M$\\
$\sw_x(A,B)=(A',B')$ & the output of the switch with initial mark~$x$\\
$p_M(v)$, $q_M(v)$ & the coordinates of the letter~$v$ in $A$ and in~$B$
   with respect to the marks~$M$: the number of unmarked letters to the
   left of~$v$, plus~$\half$ if $v$ is unmarked
   (\S\S\ref{sec:proof} and~\ref{sec:missed})\\
$\Phi$ & the injection of Theorem~\ref{thm:main}\\
$U(z)$, $V(z)$ & the positions of the letter~$z$ in the words $U$
   and~$V$\\
$L_{uv}$, $R_{uv}$ & the two sets of letters attached to a relation $u<v$
   in Theorem~\ref{thm:missedintro}\\
\bottomrule
\end{tabular}
\end{center}
The lowercase letters $u,v,w,z$ denote letters of a poset; $e$ denotes a
marked letter, and $f$ and~$g$ denote forced letters. In the
running example the letters are $a,x,y,b,c$. A prime denotes the output of
the switch. We speak of the \emph{position} of a letter in a linear extension of~$P$
and of its \emph{column} in a row; the two differ when a blank is
present. All other symbols are local to the section or the proof that
introduces them.

\section{The switch}\label{sec:switch}

Throughout this section and the next, $Q$ is a finite poset and $x$ is
one of its letters. In the applications $Q$ will be the poset~$P$ with a
blank added, and $x$ will be the element of~$P$ that was fixed in the
introduction; but nothing about blanks is needed before
Section~\ref{sec:main}.

\subsection{Rows and columns}
From now on we use the word ``row'' in a wider sense. A \emph{row} is a
word in which every letter of~$Q$ occurs exactly once. A row is
\emph{legal} if it is a linear extension of~$Q$. A relation $u<v$ of~$Q$
is \emph{violated} in a row if $v$ stands to the left of~$u$; so a row is
legal exactly when no relation is violated in it. The places of a row are
called \emph{columns} and are numbered from the left, starting with~$1$.
We write $A(v)$ for the column of the letter~$v$ in the row~$A$.

A \emph{pair of rows} $(A,B)$ consists of a \emph{top row}~$A$ and a
\emph{bottom row}~$B$. We draw $A$ above~$B$, so that the columns line up.

\subsection{The trial exchange}

\begin{definition}[Trial exchange]\label{def:trial}
Let $(A,B)$ be a pair of rows, and let $M$ be a set of letters. We call
the letters in~$M$ \emph{marked} and the other letters \emph{unmarked}.
The \emph{unmarked subword} of a row is the word that remains when the
marked letters are deleted, and the \emph{free columns} of a row are the
columns of its unmarked letters. The \emph{trial exchange with marks~$M$},
or \emph{trial} for short, produces a new pair of rows
\[
    \tr_M(A,B)=(A_M,B_M),
\]
defined as follows.
\begin{itemize}
\item In $A_M$, every marked letter is in the same column as in~$A$. The
free columns of~$A$ are filled, from left to right, with the unmarked
subword of~$B$.
\item In $B_M$, every marked letter is in the same column as in~$B$. The
free columns of~$B$ are filled, from left to right, with the unmarked
subword of~$A$.
\end{itemize}
\end{definition}

The two unmarked subwords have the same length, so the definition makes
sense, and $A_M$ and~$B_M$ are again rows. The rows $A$ and~$A_M$ have
the same free columns, and so do $B$ and~$B_M$. The trial exchange is
undone by repeating it: The marked letters are in the same columns in
$A_M$ as in~$A$, and in $B_M$ as in~$B$, and the unmarked subwords of
$A_M$ and~$B_M$ are those of $B$ and~$A$. Therefore
\begin{equation}\label{eq:twice}
   \tr_M(A_M,B_M)=(A,B).
\end{equation}

The rows $A_M$ and $B_M$ need not be legal, even if $A$ and~$B$ are. But
the damage is limited.

\begin{lemma}[What a trial can violate]\label{lem:oneendpoint}
Let $(A,B)$ be a pair of legal rows and $M$ a set of marks. If a relation
$u<v$ is violated in $A_M$ or in~$B_M$, then exactly one of the letters
$u$ and~$v$ is marked.
\end{lemma}

\begin{proof}
Consider the row~$A_M$. If $u$ and~$v$ are both marked, they are in the
same columns as in the legal row~$A$, so $u$ is to the left of~$v$. If
both are unmarked, they occur in~$A_M$ in the same order as in the legal
row~$B$, because the unmarked subword of~$B$ is entered from left to
right; again $u$ is to the left of~$v$. For~$B_M$, exchange the roles of
$A$ and~$B$ in this argument.
\end{proof}

\subsection{The procedure}

\begin{definition}[The switch]\label{def:switch}
Let $(A,B)$ be a pair of legal rows. The letter~$x$ is the \emph{initial
mark}. The \emph{switch} is the following procedure.
\begin{enumerate}
\item Put $M=\{x\}$.
\item Compute the trial exchange $\tr_M(A,B)=(A_M,B_M)$. If both rows are
legal, stop. The \emph{output} is the pair $(A',B')=(A_M,B_M)$, and
$C=M$ is the \emph{final set of marks}.
\item Otherwise, choose a relation $u<v$ that is violated in $A_M$ or
in~$B_M$. By Lemma~\ref{lem:oneendpoint}, exactly one of $u$ and~$v$ is
unmarked. Add this letter to~$M$, and return to step~2.
\end{enumerate}
A letter that can be added to~$M$ in step~3 is called \emph{forced
at~$M$}. A \emph{run} of the switch is one execution of the procedure,
with some sequence of choices in step~3.
\end{definition}

Note that every trial starts again from the original pair $(A,B)$; only
the set~$M$ changes from one round to the next. A run stops after at most
$|Q|-1$ additions, because the trial exchange with all letters marked
returns the legal pair $(A,B)$ itself.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \node[btile]  at (-1.650,0.000) {};
  \node[tile]  at (-0.990,0.000) {$a$};
  \node[mtile]  at (-0.330,0.000) {$x$};
  \node[tile]  at (0.330,0.000) {$y$};
  \node[tile]  at (0.990,0.000) {$b$};
  \node[tile]  at (1.650,0.000) {$c$};
  \node[tile]  at (-1.650,-0.720) {$b$};
  \node[tile]  at (-0.990,-0.720) {$c$};
  \node[tile]  at (-0.330,-0.720) {$a$};
  \node[mtile]  at (0.330,-0.720) {$x$};
  \node[tile]  at (0.990,-0.720) {$y$};
  \node[btile]  at (1.650,-0.720) {};
  \node[font=\small] at (0,1.25) {the original pair of rows, with $x$ marked};
  \node[font=\footnotesize] at (-1.650,0.58) {$1$};
  \node[font=\footnotesize] at (-0.990,0.58) {$2$};
  \node[font=\footnotesize] at (-0.330,0.58) {$3$};
  \node[font=\footnotesize] at (0.330,0.58) {$4$};
  \node[font=\footnotesize] at (0.990,0.58) {$5$};
  \node[font=\footnotesize] at (1.650,0.58) {$6$};
  \node[left,font=\small] at (-2.10,0.00) {top row};
  \node[left,font=\small] at (-2.10,-0.72) {bottom row};
  \node[tile]  at (-1.650,-3.100) {$b$};
  \node[tile]  at (-0.990,-3.100) {$c$};
  \node[mtile]  at (-0.330,-3.100) {$x$};
  \node[tile,forced]  at (0.330,-3.100) {$a$};
  \node[tile]  at (0.990,-3.100) {$y$};
  \node[btile]  at (1.650,-3.100) {};
  \node[btile]  at (-1.650,-3.820) {};
  \node[tile]  at (-0.990,-3.820) {$a$};
  \node[tile,forced]  at (-0.330,-3.820) {$y$};
  \node[mtile]  at (0.330,-3.820) {$x$};
  \node[tile]  at (0.990,-3.820) {$b$};
  \node[tile]  at (1.650,-3.820) {$c$};
  \node[font=\small] at (0.00,-2.35) {trial with marks $\{x\}$};
  \node[font=\small] at (0.00,-4.52) {violated: $a<x$ (top), $x<y$ (bottom)};
  \node[tile]  at (-5.350,-7.000) {$b$};
  \node[mtile]  at (-4.690,-7.000) {$a$};
  \node[mtile]  at (-4.030,-7.000) {$x$};
  \node[tile]  at (-3.370,-7.000) {$c$};
  \node[tile]  at (-2.710,-7.000) {$y$};
  \node[btile]  at (-2.050,-7.000) {};
  \node[btile]  at (-5.350,-7.720) {};
  \node[tile,forced]  at (-4.690,-7.720) {$y$};
  \node[mtile]  at (-4.030,-7.720) {$a$};
  \node[mtile]  at (-3.370,-7.720) {$x$};
  \node[tile]  at (-2.710,-7.720) {$b$};
  \node[tile]  at (-2.050,-7.720) {$c$};
  \node[font=\small] at (-3.70,-6.25) {trial with marks $\{a,x\}$};
  \node[font=\small] at (-3.70,-8.42) {violated: $a<y$ (bottom), $x<y$ (bottom)};
  \node[tile]  at (2.050,-7.000) {$b$};
  \node[tile]  at (2.710,-7.000) {$c$};
  \node[mtile]  at (3.370,-7.000) {$x$};
  \node[mtile]  at (4.030,-7.000) {$y$};
  \node[tile,forced]  at (4.690,-7.000) {$a$};
  \node[btile]  at (5.350,-7.000) {};
  \node[btile]  at (2.050,-7.720) {};
  \node[tile]  at (2.710,-7.720) {$a$};
  \node[tile]  at (3.370,-7.720) {$b$};
  \node[mtile]  at (4.030,-7.720) {$x$};
  \node[mtile]  at (4.690,-7.720) {$y$};
  \node[tile]  at (5.350,-7.720) {$c$};
  \node[font=\small] at (3.70,-6.25) {trial with marks $\{x,y\}$};
  \node[font=\small] at (3.70,-8.42) {violated: $a<x$ (top), $a<y$ (top)};
  \node[tile]  at (-1.650,-10.800) {$b$};
  \node[mtile]  at (-0.990,-10.800) {$a$};
  \node[mtile]  at (-0.330,-10.800) {$x$};
  \node[mtile]  at (0.330,-10.800) {$y$};
  \node[tile]  at (0.990,-10.800) {$c$};
  \node[btile]  at (1.650,-10.800) {};
  \node[btile]  at (-1.650,-11.520) {};
  \node[tile]  at (-0.990,-11.520) {$b$};
  \node[mtile]  at (-0.330,-11.520) {$a$};
  \node[mtile]  at (0.330,-11.520) {$x$};
  \node[mtile]  at (0.990,-11.520) {$y$};
  \node[tile]  at (1.650,-11.520) {$c$};
  \node[font=\small] at (0.00,-10.05) {trial with marks $\{a,x,y\}$};
  \node[font=\small] at (0.00,-12.22) {both rows are legal};
  \draw[flow] (0,-1.15)--(0,-2.00) node[midway,right=2pt,font=\small] {exchange the unmarked subwords};
  \draw[flow] (-1.0,-4.90)--(-3.0,-5.90) node[midway,above left=0pt,font=\small] {mark $a$};
  \draw[flow] (1.0,-4.90)--(3.0,-5.90) node[midway,above right=0pt,font=\small] {mark $y$};
  \draw[flow] (-3.4,-8.80)--(-1.9,-9.70) node[midway,above right=0pt,font=\small] {mark $y$};
  \draw[flow] (3.4,-8.80)--(1.9,-9.70) node[midway,above left=0pt,font=\small] {mark $a$};
\end{tikzpicture}
\caption{The switch on the running example. Shaded tiles are marked
letters; they stay in their columns. The empty dashed tile is the blank.
Every trial is computed from the original pair at the top; the arrows
show how the set of marks grows. A letter with a double border is out of
order with a marked letter, so it is forced. After the first trial we may
mark $a$ or~$y$. Either way the other letter is still forced in the next
trial, and both runs end with the same marks and the same legal pair.}
\label{fig:diamond}
\end{figure}

\begin{example}[The switch on the running example]\label{ex:switch}
Let $Q$ be the poset of Example~\ref{ex:running} with a blank added. We
apply the switch, with the initial mark~$x$, to the pair of rows
\[
   \blank\,a\,x\,y\,b\,c\quad\text{(top)},\qquad
   b\,c\,a\,x\,y\,\blank\quad\text{(bottom)}.
\]
Figure~\ref{fig:diamond} shows the procedure. In the first trial only
$x$ is marked. The unmarked subword of the top row is
$\blank\,a\,y\,b\,c$, and that of the bottom row is $b\,c\,a\,y\,\blank$.
Exchanging them gives the rows $b\,c\,x\,a\,y\,\blank$ and
$\blank\,a\,y\,x\,b\,c$. The relation $a<x$ is violated in the first of
these, and the relation $x<y$ in the second. So both $a$ and~$y$ are
forced, and we may mark either one.

Suppose that we mark~$a$. The trial with marks $\{a,x\}$ gives
$b\,a\,x\,c\,y\,\blank$ and $\blank\,y\,a\,x\,b\,c$. The top row is legal
now, but in the bottom row $y$ stands to the left of $a$ and~$x$. So $y$
is still forced. If we mark $y$ first instead, then $a$ is still forced.
Either way we arrive at the marks $\{a,x,y\}$, and the trial with these
marks gives the legal rows
\[
   b\,a\,x\,y\,c\,\blank\quad\text{(top)},\qquad
   \blank\,b\,a\,x\,y\,c\quad\text{(bottom)}.
\]
The blanks have moved to the opposite ends, and $x$ has stayed in
column~$3$ of the top row and in column~$4$ of the bottom row. Erasing the
blanks, we see that the pair of words $(axybc,\,bcaxy)$, with $x$ in
positions $2$ and~$4$, has been sent to the pair $(baxyc,\,baxyc)$, with
$x$ in position~$3$ both times.
\end{example}

\subsection{The Switch Lemma}
In the example, the choice in step~3 did not matter. This is always so,
and it is the main point of the following theorem. We state the theorem
for pairs of rows in which $x$ is at least as far to the left in the top
row as in the bottom row. The pairs $(\blank\Wa,\,\Wb\blank)$ of
Section~\ref{ss:idea} are of this kind, because $x$ is in column~$k$ of
the top row and in column~$k+1$ of the bottom row; and the other pairs
are covered by exchanging the two rows (Remark~\ref{rem:hyp}). In the
proof, this hypothesis is the first case of a property that every later
mark inherits (Proposition~\ref{prop:forced}).

\begin{theorem}[Switch Lemma]\label{thm:switch}
Let $x$ be a letter of a finite poset~$Q$, and let $(A,B)$ be a pair of
legal rows such that
\begin{equation}\label{eq:hyp}
    A(x)\le B(x) .
\end{equation}
Then the switch with initial mark~$x$ has the following properties.
\begin{enumerate}
\item[(a)] \emph{It is well defined.} The final set of marks~$C$, and
therefore the output $(A',B')$, do not depend on the choices made in
step~3.
\item[(b)] \emph{Marked letters keep their columns.} For every $e\in C$ we
have $A'(e)=A(e)$ and $B'(e)=B(e)$. In particular, the pair $(A',B')$
satisfies~\eqref{eq:hyp} again.
\item[(c)] \emph{It is an involution.} The switch with initial
mark~$x$, applied to $(A',B')$, has the output $(A,B)$ and the same final
set of marks~$C$.
\item[(d)] \emph{Unmarked letters obey column bounds.} For every letter
$z\notin C$ we have
\[
     A'(z)\ \ge\ B(z)\qquad\text{and}\qquad B'(z)\ \le\ A(z).
\]
\end{enumerate}
\end{theorem}

For pairs that satisfy~\eqref{eq:hyp} we write
\[
    \sw_x(A,B)=(A',B')
\]
for the output of the switch. Part~(d) says that an unmarked letter
does not move to the left when it passes from the bottom row to the top
row, and does not move to the right when it passes from the top row to the
bottom row. In Example~\ref{ex:switch} the unmarked letters are $\blank$,
$b$, and~$c$, and one can check the bounds in Figure~\ref{fig:diamond}:
For instance, $c$ passes from column~$2$ of the original bottom row to
column~$5$ of the final top row.

\begin{remark}[The role of the hypothesis]\label{rem:hyp}
The trial exchange treats the two rows alike: The trial exchange of the
pair $(B,A)$ with marks~$M$ is the pair $(B_M,A_M)$. So the switch on
$(B,A)$ makes the same trials as the switch on $(A,B)$, with the two rows
exchanged, and the same letters are forced. Hence, if $A(x)>B(x)$, the
Switch Lemma applies to the pair $(B,A)$. It shows that the switch on
$(A,B)$ is again well defined, keeps the marked letters in their columns,
and is an involution, as in parts (a), (b), and~(c); and that the column
bounds of part~(d) hold with both inequalities reversed, that is,
$A'(z)\le B(z)$ and $B'(z)\ge A(z)$ for every letter $z\notin C$. So the
hypothesis~\eqref{eq:hyp} only fixes the direction of the column bounds.

As it stands, part~(d) can fail without~\eqref{eq:hyp}. Let $Q$ consist
of two incomparable letters $u$ and~$x$, and take $A=ux$ and $B=xu$, so
that $A(x)>B(x)$. The first trial returns $(A,B)$ itself, which is legal.
The unmarked letter~$u$ stays in column~$1$ of the top row, although it
is in column~$2$ of~$B$; so $A'(u)<B(u)$.
\end{remark}

\section{Proof of the Switch Lemma}\label{sec:proof}

In this section $(A,B)$ is a pair of legal rows of the poset~$Q$ such
that~\eqref{eq:hyp} holds. The
hypothesis~\eqref{eq:hyp} is used only once, at the beginning of the proof
of Proposition~\ref{prop:forced}.

\subsection{Coordinates}
Fix a set~$M$ of marks. We give every unmarked letter the length~$1$ and
every marked letter the length~$0$, and we lay the letters of a row end
to end on the number line, starting at~$0$. An unmarked letter then
covers an interval of length~$1$ between two integers, and a marked
letter sits at an integer point. The \emph{coordinate} of a letter is the
midpoint of the piece that it covers. Figure~\ref{fig:coords} shows the
picture for the running example.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \draw[line width=0.6pt] (-0.200,0.000)--(4.200,0.000);
  \draw[line width=0.5pt] (0.000,0.000)--(0.000,-0.090);
  \node[below=2pt,font=\footnotesize] at (0.000,0.000) {$0$};
  \draw[line width=0.5pt] (0.800,0.000)--(0.800,-0.090);
  \node[below=2pt,font=\footnotesize] at (0.800,0.000) {$1$};
  \draw[line width=0.5pt] (1.600,0.000)--(1.600,-0.090);
  \node[below=2pt,font=\footnotesize] at (1.600,0.000) {$2$};
  \draw[line width=0.5pt] (2.400,0.000)--(2.400,-0.090);
  \node[below=2pt,font=\footnotesize] at (2.400,0.000) {$3$};
  \draw[line width=0.5pt] (3.200,0.000)--(3.200,-0.090);
  \node[below=2pt,font=\footnotesize] at (3.200,0.000) {$4$};
  \draw[line width=0.5pt] (4.000,0.000)--(4.000,-0.090);
  \node[below=2pt,font=\footnotesize] at (4.000,0.000) {$5$};
  \draw[line width=0.5pt,densely dashed] (0.060,0.060) rectangle (0.740,0.540);
  \draw[line width=0.5pt] (0.800,0.000) rectangle (1.600,0.600);
  \node[lab] at (1.200,0.300) {$a$};
  \draw[line width=0.5pt] (1.600,0.000) rectangle (2.400,0.600);
  \node[lab] at (2.000,0.300) {$y$};
  \draw[line width=0.5pt] (2.400,0.000) rectangle (3.200,0.600);
  \node[lab] at (2.800,0.300) {$b$};
  \draw[line width=0.5pt] (3.200,0.000) rectangle (4.000,0.600);
  \node[lab] at (3.600,0.300) {$c$};
  \draw[line width=1pt] (1.600,0.000)--(1.600,0.900);
  \node[pinhead] at (1.600,1.130) {$x$};
  \node[left,font=\small] at (-0.400,0.300) {top row};
  \draw[line width=0.6pt] (-0.200,-2.450)--(4.200,-2.450);
  \draw[line width=0.5pt] (0.000,-2.450)--(0.000,-2.540);
  \node[below=2pt,font=\footnotesize] at (0.000,-2.450) {$0$};
  \draw[line width=0.5pt] (0.800,-2.450)--(0.800,-2.540);
  \node[below=2pt,font=\footnotesize] at (0.800,-2.450) {$1$};
  \draw[line width=0.5pt] (1.600,-2.450)--(1.600,-2.540);
  \node[below=2pt,font=\footnotesize] at (1.600,-2.450) {$2$};
  \draw[line width=0.5pt] (2.400,-2.450)--(2.400,-2.540);
  \node[below=2pt,font=\footnotesize] at (2.400,-2.450) {$3$};
  \draw[line width=0.5pt] (3.200,-2.450)--(3.200,-2.540);
  \node[below=2pt,font=\footnotesize] at (3.200,-2.450) {$4$};
  \draw[line width=0.5pt] (4.000,-2.450)--(4.000,-2.540);
  \node[below=2pt,font=\footnotesize] at (4.000,-2.450) {$5$};
  \draw[line width=0.5pt] (0.000,-2.450) rectangle (0.800,-1.850);
  \node[lab] at (0.400,-2.150) {$b$};
  \draw[line width=0.5pt] (0.800,-2.450) rectangle (1.600,-1.850);
  \node[lab] at (1.200,-2.150) {$c$};
  \draw[line width=0.5pt] (1.600,-2.450) rectangle (2.400,-1.850);
  \node[lab] at (2.000,-2.150) {$a$};
  \draw[line width=0.5pt] (2.400,-2.450) rectangle (3.200,-1.850);
  \node[lab] at (2.800,-2.150) {$y$};
  \draw[line width=0.5pt,densely dashed] (3.260,-2.390) rectangle (3.940,-1.910);
  \draw[line width=1pt] (2.400,-2.450)--(2.400,-1.550);
  \node[pinhead] at (2.400,-1.320) {$x$};
  \node[left,font=\small] at (-0.400,-2.150) {bottom row};
  \node at (2.000,-4.350) {\begin{tabular}{@{}c@{\quad}*{6}{c@{\ \ }}@{}} & $\square$ & $a$ & $x$ & $y$ & $b$ & $c$\\[3pt] $p_M$ & $\tfrac{1}{2}$ & $\tfrac{3}{2}$ & $2$ & $\tfrac{5}{2}$ & $\tfrac{7}{2}$ & $\tfrac{9}{2}$\\[5pt] $q_M$ & $\tfrac{9}{2}$ & $\tfrac{5}{2}$ & $3$ & $\tfrac{7}{2}$ & $\tfrac{1}{2}$ & $\tfrac{3}{2}$\end{tabular}};
  \node[font=\small] at (2.0,2.00) {marks $M=\{x\}$};
  \draw[line width=0.6pt] (7.400,0.000)--(11.000,0.000);
  \draw[line width=0.5pt] (7.600,0.000)--(7.600,-0.090);
  \node[below=2pt,font=\footnotesize] at (7.600,0.000) {$0$};
  \draw[line width=0.5pt] (8.400,0.000)--(8.400,-0.090);
  \node[below=2pt,font=\footnotesize] at (8.400,0.000) {$1$};
  \draw[line width=0.5pt] (9.200,0.000)--(9.200,-0.090);
  \node[below=2pt,font=\footnotesize] at (9.200,0.000) {$2$};
  \draw[line width=0.5pt] (10.000,0.000)--(10.000,-0.090);
  \node[below=2pt,font=\footnotesize] at (10.000,0.000) {$3$};
  \draw[line width=0.5pt] (10.800,0.000)--(10.800,-0.090);
  \node[below=2pt,font=\footnotesize] at (10.800,0.000) {$4$};
  \draw[line width=0.5pt,densely dashed] (7.660,0.060) rectangle (8.340,0.540);
  \draw[line width=0.5pt] (8.400,0.000) rectangle (9.200,0.600);
  \node[lab] at (8.800,0.300) {$y$};
  \draw[line width=0.5pt] (9.200,0.000) rectangle (10.000,0.600);
  \node[lab] at (9.600,0.300) {$b$};
  \draw[line width=0.5pt] (10.000,0.000) rectangle (10.800,0.600);
  \node[lab] at (10.400,0.300) {$c$};
  \draw[line width=1pt] (8.400,0.000)--(8.400,0.900);
  \draw[line width=1pt] (8.400,0.900)--(8.177,1.150);
  \node[pinhead] at (8.090,1.320) {$a$};
  \draw[line width=1pt] (8.400,0.900)--(8.623,1.150);
  \node[pinhead] at (8.710,1.320) {$x$};
  \draw[line width=0.6pt] (7.400,-2.450)--(11.000,-2.450);
  \draw[line width=0.5pt] (7.600,-2.450)--(7.600,-2.540);
  \node[below=2pt,font=\footnotesize] at (7.600,-2.450) {$0$};
  \draw[line width=0.5pt] (8.400,-2.450)--(8.400,-2.540);
  \node[below=2pt,font=\footnotesize] at (8.400,-2.450) {$1$};
  \draw[line width=0.5pt] (9.200,-2.450)--(9.200,-2.540);
  \node[below=2pt,font=\footnotesize] at (9.200,-2.450) {$2$};
  \draw[line width=0.5pt] (10.000,-2.450)--(10.000,-2.540);
  \node[below=2pt,font=\footnotesize] at (10.000,-2.450) {$3$};
  \draw[line width=0.5pt] (10.800,-2.450)--(10.800,-2.540);
  \node[below=2pt,font=\footnotesize] at (10.800,-2.450) {$4$};
  \draw[line width=0.5pt] (7.600,-2.450) rectangle (8.400,-1.850);
  \node[lab] at (8.000,-2.150) {$b$};
  \draw[line width=0.5pt] (8.400,-2.450) rectangle (9.200,-1.850);
  \node[lab] at (8.800,-2.150) {$c$};
  \draw[line width=0.5pt] (9.200,-2.450) rectangle (10.000,-1.850);
  \node[lab] at (9.600,-2.150) {$y$};
  \draw[line width=0.5pt,densely dashed] (10.060,-2.390) rectangle (10.740,-1.910);
  \draw[line width=1pt] (9.200,-2.450)--(9.200,-1.550);
  \draw[line width=1pt] (9.200,-1.550)--(8.977,-1.300);
  \node[pinhead] at (8.890,-1.130) {$a$};
  \draw[line width=1pt] (9.200,-1.550)--(9.423,-1.300);
  \node[pinhead] at (9.510,-1.130) {$x$};
  \node at (9.200,-4.350) {\begin{tabular}{@{}c@{\quad}*{6}{c@{\ \ }}@{}} & $\square$ & $a$ & $x$ & $y$ & $b$ & $c$\\[3pt] $p_M$ & $\tfrac{1}{2}$ & $1$ & $1$ & $\tfrac{3}{2}$ & $\tfrac{5}{2}$ & $\tfrac{7}{2}$\\[5pt] $q_M$ & $\tfrac{7}{2}$ & $2$ & $2$ & $\tfrac{5}{2}$ & $\tfrac{1}{2}$ & $\tfrac{3}{2}$\end{tabular}};
  \node[font=\small] at (9.20,2.00) {marks $M=\{a,x\}$};
  \draw[flow] (5.0,-0.9)--(6.9,-0.9) node[midway,above=1pt,font=\small] {mark $a$};
\end{tikzpicture}
\caption{Coordinates in the running example, for the pair of rows of
Example~\ref{ex:switch}. An unmarked letter is a tile over an interval of
length~$1$. A marked letter has length~$0$ and is drawn as a pin. The
coordinate of a letter is the midpoint of its tile, or the foot of its
pin. Left: Only $x$ is marked. Right: The letter~$a$ is marked as well.
Its tile has shrunk to a point. Letters to the left of~$a$ keep their
coordinates, $a$ itself loses~$\half$, and letters to the right of~$a$
lose~$1$.}
\label{fig:coords}
\end{figure}

\begin{definition}[Coordinates]\label{def:coords}
Let $R$ be a row and $M$ a set of marks. The \emph{coordinate} of a
letter~$v$ in~$R$ with respect to~$M$ is the number of unmarked letters
to the left of~$v$ in~$R$, plus~$\half$ if $v$ is itself unmarked. We
write $p_M(v)$ for the coordinate of~$v$ in the top row~$A$, and $q_M(v)$
for its coordinate in the bottom row~$B$.
\end{definition}

So the unmarked letters of a row have the coordinates
$\half,\frac32,\frac52,\dots$ from left to right, and the marked letters
have integer coordinates. The number of unmarked letters to the left
of~$v$ in~$A$ is $A(v)-1$ minus the number of marked letters to the left
of~$v$. So we can also write
\begin{equation}\label{eq:pformula}
   p_M(v)=A(v)-1-\bigl|\{e\in M: A(e)<A(v)\}\bigr|+
       \begin{cases}\half&\text{if }v\notin M,\\ 0&\text{if }v\in M,\end{cases}
\end{equation}
and similarly for $q_M$ and~$B$. In particular, with no marks at all,
\begin{equation}\label{eq:nomarks}
   p_\emptyset(v)=A(v)-\half,\qquad q_\emptyset(v)=B(v)-\half .
\end{equation}

\begin{lemma}[Coordinates and order]\label{lem:order}
Let $M$ be a set of marks.
\begin{enumerate}
\item[(i)] Let $v$ and~$w$ be letters of a row~$R$, with coordinates
$r(v)$ and~$r(w)$ with respect to~$M$. If $v$ is to the left of~$w$, then
$r(v)\le r(w)$, and the inequality is strict unless $v$ and~$w$ are both
marked. Consequently, if $v$ and~$w$ are not both marked, then $v$ is to
the left of~$w$ if and only if $r(v)<r(w)$.
\item[(ii)] In the rows of the trial exchange $\tr_M(A,B)=(A_M,B_M)$, the
coordinates with respect to~$M$ are as follows. A marked letter~$e$ has
the coordinate $p_M(e)$ in~$A_M$ and $q_M(e)$ in~$B_M$. An unmarked
letter~$z$ has the coordinate $q_M(z)$ in~$A_M$ and $p_M(z)$ in~$B_M$.
\end{enumerate}
In short, the trial exchange keeps the coordinates of the marked letters
and swaps the two coordinates of every unmarked letter.
\end{lemma}

\begin{proof}
(i) Every unmarked letter to the left of~$v$ is also to the left of~$w$.
So the count for~$w$ is at least the count for~$v$, and it is larger by at
least~$1$ if $v$ is unmarked, because then $v$ itself is counted for~$w$.
If $v$ is unmarked, this gives $r(w)\ge r(v)+\half$. If $v$ is marked
and $w$ is unmarked, the extra~$\half$ for~$w$ makes the inequality
strict. For the last statement, suppose that $v$ and~$w$ are not both
marked. If $v$ is to the left of~$w$, then $r(v)<r(w)$, as we have just
seen. If $w$ is to the left of~$v$, the same argument with the roles
exchanged gives $r(w)<r(v)$.

(ii) A marked letter~$e$ is in the same column in~$A_M$ as in~$A$, and
the two rows have the same free columns. So the number of unmarked
letters to the left of~$e$ is the same in both rows. Now let $z$ be
unmarked, and suppose that it is the $m$th letter of the unmarked subword
of~$B$, so that $q_M(z)=m-\half$. By Definition~\ref{def:trial}, $z$ is
entered into the $m$th free column of~$A_M$. Exactly $m-1$ unmarked
letters are to its left there, so its coordinate in~$A_M$ is $m-\half$.
For~$B_M$, exchange the roles of $A$ and~$B$.
\end{proof}

\subsection{The crossing criterion}
We now express the violations of a trial exchange in terms of coordinates.
The following property of a set~$M$ of marks will be an invariant of the
procedure:
\begin{equation}\label{eq:inv}
    p_M(e)\le q_M(e)\qquad\text{for every } e\in M .
\end{equation}

\begin{lemma}[Crossing criterion]\label{lem:cross}
Let $M$ be a set of marks for which~\eqref{eq:inv} holds, and let $u<v$
be a relation of~$Q$ such that exactly one of $u$ and~$v$ is marked. Then
the relation is violated in $A_M$ or in~$B_M$ if and only if
\begin{equation}\label{eq:cross}
     p_M(v)\ \le\ q_M(u).
\end{equation}
More precisely, if $v$ is the marked letter, then the relation is never
violated in~$B_M$, and it is violated in~$A_M$ exactly
when~\eqref{eq:cross} holds. If $u$ is the marked letter, then the
relation is never violated in~$A_M$, and it is violated in~$B_M$ exactly
when~\eqref{eq:cross} holds. Moreover, if~\eqref{eq:cross} holds, then
\begin{equation}\label{eq:chain}
     p_M(u)<p_M(v)\le q_M(u)<q_M(v).
\end{equation}
\end{lemma}

The name comes from the picture. Suppose that $v$ is marked, so that it
stays at $p_M(v)$ in the top row. The unmarked letter~$u$ arrives in the
top row with its bottom coordinate $q_M(u)$. If~\eqref{eq:cross} holds,
it lands to the right of~$v$: The two letters have crossed. In
Figure~\ref{fig:coords} (left), the tile~$a$ of the bottom row lies over
the interval from $2$ to~$3$, and the pin~$x$ of the top row stands
at~$2$; so $a$ will land to the right of~$x$.

\begin{proof}
Write $p=p_M$ and $q=q_M$. Since $A$ and~$B$ are legal, $u$ is to the left
of~$v$ in both, and since $u$ and~$v$ are not both marked,
Lemma~\ref{lem:order}(i) gives
\begin{equation}\label{eq:legal}
     p(u)<p(v)\qquad\text{and}\qquad q(u)<q(v).
\end{equation}
Suppose first that $v$ is marked and $u$ is not. By
Lemma~\ref{lem:order}(ii), the coordinates of $u$ and~$v$ are $q(u)$ and
$p(v)$ in~$A_M$, and $p(u)$ and $q(v)$ in~$B_M$. By
Lemma~\ref{lem:order}(i), the relation holds in~$A_M$ if and only if
$q(u)<p(v)$, and it holds in~$B_M$ if and only if $p(u)<q(v)$. The second
inequality is always true, because $p(u)<p(v)\le q(v)$ by~\eqref{eq:legal}
and the invariant~\eqref{eq:inv} for the marked letter~$v$.

Suppose now that $u$ is marked and $v$ is not. Then the coordinates of
$u$ and~$v$ are $p(u)$ and $q(v)$ in~$A_M$, and $q(u)$ and $p(v)$
in~$B_M$. The relation holds in~$A_M$ if and only if $p(u)<q(v)$, which is
always true because $p(u)\le q(u)<q(v)$ by the invariant for~$u$
and~\eqref{eq:legal}. It holds in~$B_M$ if and only if $q(u)<p(v)$.

In both cases the relation is violated exactly when $q(u)<p(v)$ fails,
that is, when~\eqref{eq:cross} holds. The chain~\eqref{eq:chain} is
\eqref{eq:legal} combined with~\eqref{eq:cross}.
\end{proof}

In Figure~\ref{fig:coords} (left), where only~$x$ is marked, we have
$p_M(x)=2\le\frac52=q_M(a)$, so the relation $a<x$ is violated, in the top
row. We also have $p_M(y)=\frac52\le 3=q_M(x)$, so the relation $x<y$ is
violated, in the bottom row. This agrees with Example~\ref{ex:switch}.

\subsection{Persistence}
The next lemma is the heart of the proof. It says that a comparison
between a top coordinate and a bottom coordinate survives when one more
letter~$f$ is marked, provided that the coordinates of~$f$ itself are
in the right order, $p_M(f)\le q_M(f)$.

\begin{lemma}[Persistence]\label{lem:persist}
Let $M$ be a set of marks, and let $f$ be an unmarked letter with
$p_M(f)\le q_M(f)$. Put $\Mf=M\cup\{f\}$. Then for all letters $u$
and~$v$, which may be marked or unmarked, equal or different,
\[
    p_M(u)\le q_M(v)\qquad\text{implies}\qquad
    p_{\Mf}(u)\le q_{\Mf}(v).
\]
\end{lemma}

In Figure~\ref{fig:coords} the new mark is $f=a$, with
$p_M(a)=\frac32\le\frac52=q_M(a)$. The comparison
$p_M(y)=\frac52\le3=q_M(x)$ on the left becomes
$\frac32\le2$ on the right.

\begin{proof}
When $f$ becomes marked, its tile shrinks to its midpoint
(Figure~\ref{fig:coords}). So in the top row the coordinate of a
letter~$w$ decreases by an amount $d_A(w)$ that equals~$0$ if $w$ is to
the left of~$f$, equals~$\half$ if $w=f$, and equals~$1$ if $w$ is to the
right of~$f$. In the bottom row the coordinates decrease by amounts
$d_B(w)$ that are defined in the same way, with $B$ in place of~$A$.
Thus
\[
    p_{\Mf}(u)=p_M(u)-d_A(u),\qquad q_{\Mf}(v)=q_M(v)-d_B(v).
\]
If $d_A(u)\ge d_B(v)$, the right side of the comparison decreases by no
more than the left side, and the comparison survives.

Now suppose that $d_A(u)<d_B(v)$. Then $d_A(u)\le\half$, so in the top
row $u$ is equal to~$f$ or to the left of~$f$. Also $d_B(v)\ge\half$, so
in the bottom row $v$ is equal to~$f$ or to the right of~$f$. By
Lemma~\ref{lem:order}(i), applied with the marks~$\Mf$ to the rows $A$
and~$B$,
\[
    p_{\Mf}(u)\ \le\ p_{\Mf}(f)\ =\ p_M(f)-\half\ \le\ q_M(f)-\half
       \ =\ q_{\Mf}(f)\ \le\ q_{\Mf}(v).
\]
The middle inequality is the hypothesis on~$f$. (In this case the
comparison holds after the marking whether or not it held before.)
\end{proof}

\subsection{Forced marks stay forced}
We call a set~$M$ of marks \emph{reachable} if some run of the switch
arrives at it, that is, if $M$ is obtained from~$\{x\}$ by adding letters one
at a time, each of them forced at the moment when it is added.

\begin{proposition}[Forced marks stay forced]\label{prop:forced}
Let $M$ be a reachable set of marks.
\begin{enumerate}
\item[(i)] The invariant~\eqref{eq:inv} holds for~$M$.
\item[(ii)] If a letter~$f$ is forced at~$M$, then $p_M(f)<q_M(f)$.
\item[(iii)] If two different letters $f$ and~$g$ are both forced
at~$M$, then $f$ is forced at $M\cup\{g\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first show that~\eqref{eq:inv} holds for $M=\{x\}$.
By~\eqref{eq:pformula}, $p_{\{x\}}(x)=A(x)-1$ and $q_{\{x\}}(x)=B(x)-1$,
because no marked letter is to the left of~$x$. So~\eqref{eq:inv} for
$M=\{x\}$ is the hypothesis~\eqref{eq:hyp}.

Now let $M$ be a set for which~\eqref{eq:inv} holds, and let $f$ be
forced at~$M$. This means that some relation $u<v$ is violated
in~$\tr_M(A,B)$ and that $f$ is its unmarked letter. By
Lemma~\ref{lem:cross} the chain~\eqref{eq:chain} holds; it contains both
$p_M(u)<q_M(u)$ and $p_M(v)<q_M(v)$, so $p_M(f)<q_M(f)$. This
proves~(ii) for~$M$. By Lemma~\ref{lem:persist}, the comparisons
$p(e)\le q(e)$ for $e\in M$ and for $e=f$ survive when $f$ is marked. So
the invariant holds for $M\cup\{f\}$. By induction on the number of
letters added, (i)~holds for every reachable set, and then so does~(ii).

For~(iii), let $u<v$ be a violated relation that forces~$f$ at~$M$. By
Lemma~\ref{lem:cross}, $p_M(v)\le q_M(u)$. The letter~$g$ is forced
at~$M$, so $p_M(g)<q_M(g)$ by~(ii). We apply Lemma~\ref{lem:persist} to
the new mark~$g$ and to the comparison $p_M(v)\le q_M(u)$; note that $v$
and~$u$ play the roles of $u$ and~$v$ in that lemma. We obtain
$p_{\Mf}(v)\le q_{\Mf}(u)$ for $\Mf=M\cup\{g\}$. The set $\Mf$ is
reachable, so it satisfies the invariant by~(i). The letter~$g$ is
unmarked at~$M$ and different from~$f$, so it is neither $u$ nor~$v$;
hence exactly one of $u$ and~$v$ is in~$\Mf$. So Lemma~\ref{lem:cross}
applies to~$\Mf$ and shows that the relation $u<v$ is still violated.
Its unmarked letter is still~$f$. Hence $f$ is forced at~$\Mf$.
\end{proof}

\subsection{The final set of marks is unique}

\begin{proposition}[Uniqueness]\label{prop:unique}
All runs of the switch on $(A,B)$ with initial mark~$x$ end with the
same final set of marks.
\end{proposition}

The proof is the argument that one sees in Figure~\ref{fig:diamond}:
Two different first steps can always be completed to a diamond.

\begin{proof}
We prove a more general statement: For every reachable set~$M$, all runs
that pass through~$M$ end with the same set. We use induction on the
number of unmarked letters. If no letter is forced at~$M$, the procedure
stops, and the final set is~$M$. Otherwise, let $f$ and~$g$ be forced
at~$M$. By induction, all runs that pass through $M\cup\{f\}$ end with
the same set~$C_f$, and all runs that pass through $M\cup\{g\}$ end with
the same set~$C_g$. We have to show that $C_f=C_g$, and we may assume
that $f\ne g$. By Proposition~\ref{prop:forced}(iii), $g$ is forced at
$M\cup\{f\}$. So the set $M\cup\{f,g\}$ is reachable, and some run passes
through $M\cup\{f\}$ and then through $M\cup\{f,g\}$; it ends
with~$C_f$. In the same way, some run passes through $M\cup\{g\}$ and
then through $M\cup\{f,g\}$; it ends with~$C_g$. By induction, all runs
that pass through $M\cup\{f,g\}$ end with the same set. Hence $C_f=C_g$.
\end{proof}

\subsection{Reversal}

\begin{proposition}[Reversal]\label{prop:reverse}
Let $(A',B')$ be the output of the switch on $(A,B)$ with initial
mark~$x$, and let $C$ be the final set of marks. Then the switch on
$(A',B')$ with initial mark~$x$ has the output $(A,B)$ and the final
set~$C$.
\end{proposition}

\begin{proof}
By definition, $(A',B')=\tr_C(A,B)$. The letters of~$C$ are in the same
columns in~$A'$ as in~$A$, and in~$B'$ as in~$B$. So $(A',B')$ is a pair
of legal rows that satisfies~\eqref{eq:hyp}, and all the results of this
section apply to it. We write $p'_M$ and~$q'_M$ for the coordinates in
$A'$ and~$B'$.

The formula~\eqref{eq:pformula} shows that the coordinate $p_M(v)$
depends only on the column of~$v$, on the columns of the letters
of~$M$, and on whether $v$ belongs to~$M$. If $M\subseteq C$ and
$v\in C$, all these columns are the same in~$A'$ as in~$A$. The same
holds for the bottom rows. Therefore
\begin{equation}\label{eq:samecoords}
    p'_M(v)=p_M(v)\quad\text{and}\quad q'_M(v)=q_M(v)\qquad
    \text{whenever } M\subseteq C \text{ and } v\in C .
\end{equation}

Consider a run of the switch on $(A,B)$. It passes through sets
\[
    \{x\}=M_0\subset M_1\subset\dots\subset M_h=C,\qquad
    M_j=M_{j-1}\cup\{f_j\},
\]
where $f_j$ is forced at~$M_{j-1}$ by a violated relation $u_j<v_j$. One
of the letters $u_j$ and~$v_j$ is in~$M_{j-1}$ and the other one
is~$f_j$, so both belong to~$C$. We claim that the same sequence of
sets is a run of the switch on $(A',B')$. Suppose that this run has
arrived at~$M_{j-1}$. Then $M_{j-1}$ is reachable for $(A',B')$, so it
satisfies the invariant for $(A',B')$ by
Proposition~\ref{prop:forced}(i). By Lemma~\ref{lem:cross} for $(A,B)$ we
have $p_{M_{j-1}}(v_j)\le q_{M_{j-1}}(u_j)$, and by~\eqref{eq:samecoords}
the same inequality holds for $p'$ and~$q'$. By Lemma~\ref{lem:cross} for
$(A',B')$, the relation $u_j<v_j$ is violated in
$\tr_{M_{j-1}}(A',B')$. So $f_j$ is forced, and the run may continue
to~$M_j$.

When the run arrives at~$C$, the trial exchange gives
$\tr_C(A',B')=(A,B)$ by~\eqref{eq:twice}. These rows are legal, so the
run stops with the output $(A,B)$ and the final set~$C$. By
Proposition~\ref{prop:unique}, applied to $(A',B')$, every run of the
switch on $(A',B')$ ends with~$C$ and hence has this output.
\end{proof}

\subsection{Column bounds}

\begin{proposition}[Column bounds]\label{prop:bounds}
Let $(A',B')$ be the output of the switch, and let $C$ be the final set
of marks. Then $A'(z)\ge B(z)$ and $B'(z)\le A(z)$ for every letter
$z\notin C$.
\end{proposition}

\begin{proof}
Write $p=p_C$ and $q=q_C$. Recall that the top rows $A$ and~$A'$ have
the same free columns, and so do the bottom rows $B$ and~$B'$. A marked
letter~$e$ is to the left of the $m$th free column of the top row exactly
when fewer than~$m$ unmarked letters are to its left, that is, when
$p(e)<m$. So the $m$th free column of the top row is the column with the
number
\[
     m+\bigl|\{e\in C:p(e)<m\}\bigr| ,
\]
and the $m$th free column of the bottom row has the number
$m+|\{e\in C:q(e)<m\}|$. The set~$C$ is reachable, so $p(e)\le q(e)$ for
all $e\in C$ by Proposition~\ref{prop:forced}(i). Hence $q(e)<m$ implies
$p(e)<m$, and the $m$th free column of the top row is not to the left of
the $m$th free column of the bottom row.

Let $z$ be an unmarked letter. If $z$ is the $m$th unmarked letter
of~$B$, it is in the $m$th free column of the bottom row in~$B$ and in
the $m$th free column of the top row in~$A'$; so $A'(z)\ge B(z)$. If $z$
is the $m$th unmarked letter of~$A$, it is in the $m$th free column of
the top row in~$A$ and of the bottom row in~$B'$; so $B'(z)\le A(z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:switch}]
Part~(a) is Proposition~\ref{prop:unique}. Part~(b) holds because the
output is the trial exchange $\tr_C(A,B)$, which keeps the letters of~$C$
in their columns; and $x\in C$. Part~(c) is
Proposition~\ref{prop:reverse}, and part~(d) is
Proposition~\ref{prop:bounds}.
\end{proof}

\section{The injection}\label{sec:main}

We return to the poset~$P$ with $n$~elements and its element~$x$, and we
fix $k$ with $1<k<n$.

\subsection{Padding}
Let $\Pb$ be the poset that is obtained from~$P$ by adding one new
element, the blank~$\blank$, which is incomparable with every element
of~$P$. The legal rows of~$\Pb$ are the linear extensions of~$P$ with a
blank inserted somewhere; they have $n+1$ columns. No relation of~$\Pb$
involves the blank. Therefore the blank is never forced, and \emph{the
blank is never marked}, since the initial mark is always~$x$.

For a linear extension~$W$ of~$P$ we write $\blank W$ and $W\blank$ for the rows with
the blank in the first and in the last column. If $x$ is in position~$m$
of~$W$, then $x$ is in column~$m+1$ of $\blank W$ and in column~$m$
of~$W\blank$.

\subsection{The map}

\begin{definition}[The injection~$\Phi$]\label{def:phi}
Let $(\Wa,\Wb)\in\EP_{k-1}\times\EP_{k+1}$. Apply the switch of the
poset~$\Pb$, with the initial mark~$x$, to the pair of rows
$(\blank\Wa,\,\Wb\blank)$. By Proposition~\ref{prop:phi} below, the output
has the form $(U\blank,\,\blank V)$. We put $\Phi(\Wa,\Wb)=(U,V)$.
\end{definition}

The switch may be applied, because $x$ is in column~$k$ of~$\blank\Wa$
and in column~$k+1$ of~$\Wb\blank$, so that the hypothesis~\eqref{eq:hyp}
holds. Example~\ref{ex:switch} and Figure~\ref{fig:diamond} show the
computation of $\Phi(axybc,\,bcaxy)=(baxyc,\,baxyc)$.

\begin{proposition}[The switch on padded rows]\label{prop:phi}
For $(\Wa,\Wb)\in\EP_{k-1}\times\EP_{k+1}$, the output of the switch
$\sw_x(\blank\Wa,\,\Wb\blank)$ has the form $(U\blank,\,\blank V)$
with $U,V\in\EP_k$. The map $\Phi$ is an injection, and
\begin{equation}\label{eq:inverse}
   \sw_x(U\blank,\,\blank V)=(\blank\Wa,\,\Wb\blank)
   \qquad\text{whenever }\Phi(\Wa,\Wb)=(U,V).
\end{equation}
\end{proposition}

\begin{proof}
Let $(A',B')$ be the output. The blank is unmarked, so the column bounds
of Theorem~\ref{thm:switch}(d) apply to it. The blank is in the last
column, $n+1$, of the bottom row~$\Wb\blank$; so its column in~$A'$ is at
least $n+1$, and $A'=U\blank$ for some word~$U$. The blank is in the first
column of the top row~$\blank\Wa$; so its column in~$B'$ is at most~$1$,
and $B'=\blank V$ for some word~$V$. Since $A'$ and~$B'$ are legal, $U$
and~$V$ are linear extensions of~$P$. By
Theorem~\ref{thm:switch}(b), $x$ is still in column~$k$ of~$A'$ and in
column~$k+1$ of~$B'$. So $x$ is in position~$k$ of~$U$ and, because of
the leading blank, in position~$k$ of~$V$.

Equation~\eqref{eq:inverse} is Theorem~\ref{thm:switch}(c). It shows that
$(\Wa,\Wb)$ can be recovered from $\Phi(\Wa,\Wb)$, so $\Phi$ is an
injection.
\end{proof}

\begin{remark}[The first trial is the slide]\label{rem:slide}
Consider the first trial in Definition~\ref{def:phi}, with the single
mark~$x$. Write $\Wb=h_1h_2\dots h_n$, so that $h_{k+1}=x$. The top row
of the trial has $x$ in column~$k$, and its other columns are filled with
$h_1,\dots,h_k,h_{k+2},\dots,h_n,\blank$. So it reads
$h_1\dots h_{k-1}\,x\,h_k\,h_{k+2}\dots h_n\,\blank$: This is the
word~$\Wb$ in which $x$ has changed places with its left neighbor,
followed by the blank. In the same way, the bottom row is the blank
followed by the word~$\Wa$ in which $x$ has changed places with its right
neighbor. So the first trial performs the slide of the introduction,
and the two results trade rows. If both results are linear extensions,
the switch stops, and $\Phi$ is the slide. Otherwise, forced marks repair
it.

The same computation applies to a pair of rows $(U\blank,\,\blank V)$
with $U,V\in\EP_k$, which is used in the proof of
Theorem~\ref{thm:equality}. The top row of the first
trial is the blank followed by the word~$V$ in which $x$ has changed
places with its left neighbor. The bottom row is the word~$U$ in which
$x$ has changed places with its right neighbor, followed by the blank.
\end{remark}

\subsection{The image}
To decide whether a pair lies in the image of~$\Phi$, we run the switch
backwards. By the Switch Lemma, running it backwards is the same as
running it.

\begin{proposition}[Test for the image]\label{prop:test}
Let $(U,V)\in\EP_k\times\EP_k$, and let $(A',B')$ be the output of the
switch $\sw_x(U\blank,\,\blank V)$. Then $(U,V)$ lies in the image
of~$\Phi$ if and only if the blank is in the first column of~$A'$ and in
the last column of~$B'$. In that case, $A'=\blank\Wa$ and $B'=\Wb\blank$
for the unique pair $(\Wa,\Wb)$ with $\Phi(\Wa,\Wb)=(U,V)$.
\end{proposition}

\begin{proof}
The switch may be applied to $(U\blank,\,\blank V)$, because $x$ is in
column~$k$ of~$U\blank$ and in column~$k+1$ of~$\blank V$. If
$(U,V)=\Phi(\Wa,\Wb)$, then $(A',B')=(\blank\Wa,\,\Wb\blank)$
by~\eqref{eq:inverse}, and the blanks are where we claim. Conversely,
suppose that $A'=\blank\Wa$ and $B'=\Wb\blank$ for some words $\Wa$
and~$\Wb$. These are linear extensions of~$P$, and $x$ is in column~$k$
of~$A'$ and in column~$k+1$ of~$B'$ by Theorem~\ref{thm:switch}(b). So
$\Wa\in\EP_{k-1}$ and $\Wb\in\EP_{k+1}$. By Theorem~\ref{thm:switch}(c),
$\sw_x(\blank\Wa,\,\Wb\blank)=(U\blank,\,\blank V)$, which means
that $\Phi(\Wa,\Wb)=(U,V)$.
\end{proof}

The missed pairs can also be recognized by their marks.

\begin{proposition}[Missed pairs]\label{prop:missed}
Let $(U,V)\in\EP_k\times\EP_k$, and let $C$ be the final set of marks of
the switch on $(U\blank,\,\blank V)$ with initial mark~$x$. Then $(U,V)$
is missed by~$\Phi$ if and only if $C$ contains the first letter of~$U$
or the last letter of~$V$.
\end{proposition}

\begin{proof}
The output is the trial exchange with marks~$C$. Its top row receives the
unmarked subword of~$\blank V$, which begins with the blank. So the blank
is entered into the first free column of the top row. This is column~$1$
if and only if the letter in column~$1$ of~$U\blank$, the first letter
of~$U$, is unmarked. In the same way, the bottom row receives the unmarked
subword of~$U\blank$, which ends with the blank. So the blank is entered
into the last free column of the bottom row, and this is column~$n+1$ if
and only if the last letter of~$V$ is unmarked. Now apply
Proposition~\ref{prop:test}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \node[tile]  at (-1.650,0.000) {$b$};
  \node[tile]  at (-0.990,0.000) {$a$};
  \node[mtile]  at (-0.330,0.000) {$x$};
  \node[tile]  at (0.330,0.000) {$y$};
  \node[tile]  at (0.990,0.000) {$c$};
  \node[btile]  at (1.650,0.000) {};
  \node[btile]  at (-1.650,-0.720) {};
  \node[tile]  at (-0.990,-0.720) {$b$};
  \node[tile]  at (-0.330,-0.720) {$a$};
  \node[mtile]  at (0.330,-0.720) {$x$};
  \node[tile]  at (0.990,-0.720) {$y$};
  \node[tile]  at (1.650,-0.720) {$c$};
  \node[btile]  at (4.250,0.000) {};
  \node[mtile]  at (4.910,0.000) {$a$};
  \node[mtile]  at (5.570,0.000) {$x$};
  \node[mtile]  at (6.230,0.000) {$y$};
  \node[tile]  at (6.890,0.000) {$b$};
  \node[tile]  at (7.550,0.000) {$c$};
  \node[tile]  at (4.250,-0.720) {$b$};
  \node[tile]  at (4.910,-0.720) {$c$};
  \node[mtile]  at (5.570,-0.720) {$a$};
  \node[mtile]  at (6.230,-0.720) {$x$};
  \node[mtile]  at (6.890,-0.720) {$y$};
  \node[btile]  at (7.550,-0.720) {};
  \draw[flow] (2.3,-0.36)--(3.6,-0.36) node[midway,above=1pt,font=\small] {switch};
  \node[right,font=\small,align=left] at (8.05,-0.36) {blanks in columns~1\\ (top) and 6 (bottom):\\ in the image};
  \node[tile]  at (-1.650,-2.600) {$a$};
  \node[tile]  at (-0.990,-2.600) {$b$};
  \node[mtile]  at (-0.330,-2.600) {$x$};
  \node[tile]  at (0.330,-2.600) {$y$};
  \node[tile]  at (0.990,-2.600) {$c$};
  \node[btile]  at (1.650,-2.600) {};
  \node[btile]  at (-1.650,-3.320) {};
  \node[tile]  at (-0.990,-3.320) {$b$};
  \node[tile]  at (-0.330,-3.320) {$a$};
  \node[mtile]  at (0.330,-3.320) {$x$};
  \node[tile]  at (0.990,-3.320) {$y$};
  \node[tile]  at (1.650,-3.320) {$c$};
  \node[mtile]  at (4.250,-2.600) {$a$};
  \node[btile]  at (4.910,-2.600) {};
  \node[mtile]  at (5.570,-2.600) {$x$};
  \node[mtile]  at (6.230,-2.600) {$y$};
  \node[tile]  at (6.890,-2.600) {$b$};
  \node[tile]  at (7.550,-2.600) {$c$};
  \node[tile]  at (4.250,-3.320) {$b$};
  \node[tile]  at (4.910,-3.320) {$c$};
  \node[mtile]  at (5.570,-3.320) {$a$};
  \node[mtile]  at (6.230,-3.320) {$x$};
  \node[mtile]  at (6.890,-3.320) {$y$};
  \node[btile]  at (7.550,-3.320) {};
  \draw[flow] (2.3,-2.96)--(3.6,-2.96) node[midway,above=1pt,font=\small] {switch};
  \node[right,font=\small,align=left] at (8.05,-2.96) {top blank in\\ column~2, stopped\\ by $a$: missed};
  \node[left,font=\small] at (-2.1,-0.36) {(a)};
  \node[left,font=\small] at (-2.1,-2.96) {(b)};
\end{tikzpicture}
\caption{The test for the image in the running example, with $k=3$.
In each panel the top row is $U\blank$ and the bottom row is~$\blank V$.
(a)~The pair $(U,V)=(baxyc,\,baxyc)$ lies in the image: The switch returns
the blanks to the first column of the top row and the last column of the
bottom row, and erasing them gives the preimage $(axybc,\,bcaxy)$ of
Example~\ref{ex:switch}. (b)~The pair $(abxyc,\,baxyc)$ is missed. The
first letter~$a$ of the top word becomes marked, so the blank cannot
reach the first column.}
\label{fig:test}
\end{figure}

Figure~\ref{fig:test} shows both outcomes in the running example, and
Figure~\ref{fig:grid} shows all $64$ pairs in $\EP_3\times\EP_3$. Exactly
$28$ of them are missed, in accordance with $\df=64-36$.
Example~\ref{ex:rule} explains the pattern of Figure~\ref{fig:grid},
and Section~\ref{sec:missed} describes the missed pairs of any poset
without running the switch.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \node[left,lab] at (-0.12,-0.310) {$abxyc$};
  \fill[black!45] (0.000,0.000)--(0.620,0.000)--(0.000,-0.620)--cycle;
  \fill[black!20] (0.620,0.000)--(0.620,-0.620)--(0.000,-0.620)--cycle;
  \fill[black!45] (0.620,0.000)--(1.240,0.000)--(0.620,-0.620)--cycle;
  \fill[black!20] (1.240,0.000)--(1.240,-0.620)--(0.620,-0.620)--cycle;
  \fill[black!45] (1.240,0.000)--(1.860,0.000)--(1.240,-0.620)--cycle;
  \fill[black!45] (1.860,0.000)--(2.480,0.000)--(1.860,-0.620)--cycle;
  \fill[black!20] (3.100,0.000)--(3.100,-0.620)--(2.480,-0.620)--cycle;
  \fill[black!20] (3.720,0.000)--(3.720,-0.620)--(3.100,-0.620)--cycle;
  \node[left,lab] at (-0.12,-0.930) {$acxyb$};
  \fill[black!45] (0.000,-0.620)--(0.620,-0.620)--(0.000,-1.240)--cycle;
  \fill[black!20] (0.620,-0.620)--(0.620,-1.240)--(0.000,-1.240)--cycle;
  \fill[black!45] (0.620,-0.620)--(1.240,-0.620)--(0.620,-1.240)--cycle;
  \fill[black!20] (1.240,-0.620)--(1.240,-1.240)--(0.620,-1.240)--cycle;
  \fill[black!45] (1.240,-0.620)--(1.860,-0.620)--(1.240,-1.240)--cycle;
  \fill[black!45] (1.860,-0.620)--(2.480,-0.620)--(1.860,-1.240)--cycle;
  \fill[black!20] (3.100,-0.620)--(3.100,-1.240)--(2.480,-1.240)--cycle;
  \fill[black!20] (3.720,-0.620)--(3.720,-1.240)--(3.100,-1.240)--cycle;
  \node[left,lab] at (-0.12,-1.550) {$abxcy$};
  \fill[black!45] (0.000,-1.240)--(0.620,-1.240)--(0.000,-1.860)--cycle;
  \fill[black!45] (0.620,-1.240)--(1.240,-1.240)--(0.620,-1.860)--cycle;
  \fill[black!45] (1.240,-1.240)--(1.860,-1.240)--(1.240,-1.860)--cycle;
  \fill[black!45] (1.860,-1.240)--(2.480,-1.240)--(1.860,-1.860)--cycle;
  \node[left,lab] at (-0.12,-2.170) {$acxby$};
  \fill[black!45] (0.000,-1.860)--(0.620,-1.860)--(0.000,-2.480)--cycle;
  \fill[black!45] (0.620,-1.860)--(1.240,-1.860)--(0.620,-2.480)--cycle;
  \fill[black!45] (1.240,-1.860)--(1.860,-1.860)--(1.240,-2.480)--cycle;
  \fill[black!45] (1.860,-1.860)--(2.480,-1.860)--(1.860,-2.480)--cycle;
  \node[left,lab] at (-0.12,-2.790) {$baxyc$};
  \fill[black!20] (0.620,-2.480)--(0.620,-3.100)--(0.000,-3.100)--cycle;
  \fill[black!20] (1.240,-2.480)--(1.240,-3.100)--(0.620,-3.100)--cycle;
  \fill[black!20] (3.100,-2.480)--(3.100,-3.100)--(2.480,-3.100)--cycle;
  \fill[black!20] (3.720,-2.480)--(3.720,-3.100)--(3.100,-3.100)--cycle;
  \node[left,lab] at (-0.12,-3.410) {$caxyb$};
  \fill[black!20] (0.620,-3.100)--(0.620,-3.720)--(0.000,-3.720)--cycle;
  \fill[black!20] (1.240,-3.100)--(1.240,-3.720)--(0.620,-3.720)--cycle;
  \fill[black!20] (3.100,-3.100)--(3.100,-3.720)--(2.480,-3.720)--cycle;
  \fill[black!20] (3.720,-3.100)--(3.720,-3.720)--(3.100,-3.720)--cycle;
  \node[left,lab] at (-0.12,-4.030) {$baxcy$};
  \node[left,lab] at (-0.12,-4.650) {$caxby$};
  \node[rotate=90,anchor=west,lab] at (0.310,0.12) {$baxcy$};
  \node[rotate=90,anchor=west,lab] at (0.930,0.12) {$caxby$};
  \node[rotate=90,anchor=west,lab] at (1.550,0.12) {$baxyc$};
  \node[rotate=90,anchor=west,lab] at (2.170,0.12) {$caxyb$};
  \node[rotate=90,anchor=west,lab] at (2.790,0.12) {$abxcy$};
  \node[rotate=90,anchor=west,lab] at (3.410,0.12) {$acxby$};
  \node[rotate=90,anchor=west,lab] at (4.030,0.12) {$abxyc$};
  \node[rotate=90,anchor=west,lab] at (4.650,0.12) {$acxyb$};
  \draw[line width=0.5pt] (0.000,0)--(0.000,-4.960);
  \draw[line width=0.5pt] (0,0.000)--(4.960,0.000);
  \draw[line width=0.5pt] (0.620,0)--(0.620,-4.960);
  \draw[line width=0.5pt] (0,-0.620)--(4.960,-0.620);
  \draw[line width=0.5pt] (1.240,0)--(1.240,-4.960);
  \draw[line width=0.5pt] (0,-1.240)--(4.960,-1.240);
  \draw[line width=0.5pt] (1.860,0)--(1.860,-4.960);
  \draw[line width=0.5pt] (0,-1.860)--(4.960,-1.860);
  \draw[line width=0.5pt] (2.480,0)--(2.480,-4.960);
  \draw[line width=0.5pt] (0,-2.480)--(4.960,-2.480);
  \draw[line width=0.5pt] (3.100,0)--(3.100,-4.960);
  \draw[line width=0.5pt] (0,-3.100)--(4.960,-3.100);
  \draw[line width=0.5pt] (3.720,0)--(3.720,-4.960);
  \draw[line width=0.5pt] (0,-3.720)--(4.960,-3.720);
  \draw[line width=0.5pt] (4.340,0)--(4.340,-4.960);
  \draw[line width=0.5pt] (0,-4.340)--(4.960,-4.340);
  \draw[line width=0.5pt] (4.960,0)--(4.960,-4.960);
  \draw[line width=0.5pt] (0,-4.960)--(4.960,-4.960);
  \node[font=\small] at (2.480,1.55) {bottom word $V$};
  \node[font=\small,rotate=90] at (-1.75,-2.480) {top word $U$};
  \draw[line width=0.5pt] (5.860,-0.900) rectangle (6.480,-1.520);
  \node[right,font=\small,align=left] at (6.630,-1.210) {in the image (36 pairs)};
  \fill[black!45] (5.860,-2.150)--(6.480,-2.150)--(5.860,-2.770)--cycle;
  \draw[line width=0.5pt] (5.860,-2.150) rectangle (6.480,-2.770);
  \node[right,font=\small,align=left] at (6.630,-2.460) {missed: the first letter\\ of $U$ is marked};
  \fill[black!20] (6.480,-3.400)--(6.480,-4.020)--(5.860,-4.020)--cycle;
  \draw[line width=0.5pt] (5.860,-3.400) rectangle (6.480,-4.020);
  \node[right,font=\small,align=left] at (6.630,-3.710) {missed: the last letter\\ of $V$ is marked};
  \fill[black!45] (5.860,-4.650)--(6.480,-4.650)--(5.860,-5.270)--cycle;
  \fill[black!20] (6.480,-4.650)--(6.480,-5.270)--(5.860,-5.270)--cycle;
  \draw[line width=0.5pt] (5.860,-4.650) rectangle (6.480,-5.270);
  \node[right,font=\small,align=left] at (6.630,-4.960) {missed: both (4 pairs)};
\end{tikzpicture}
\caption{What the defect counts in the running example, with $k=3$.
Each cell is a pair $(U,V)$ of words with $x$ in position~$3$. The
$36$~white cells are the image of~$\Phi$. The $28$~cells with shading are
the missed pairs, sorted by the criterion of
Proposition~\ref{prop:missed}: The upper left half of a cell is shaded
dark if the switch marks the first letter of~$U$, and the lower right half
is shaded light if it marks the last letter of~$V$.}
\label{fig:grid}
\end{figure}

\subsection{Proofs of Theorem~\ref{thm:main} and
Corollary~\ref{cor:sharpP}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The map~$\Phi$ of Definition~\ref{def:phi} is an injection by
Proposition~\ref{prop:phi}. A run of the switch on rows with $n+1$
columns makes at most $n$~trials, because the blank and~$x$ are never
added to the marks. Each trial builds two rows and tabulates the column
of every letter, in $O(n)$ steps, and then checks each relation of~$P$ in
both rows in a constant number of steps. If $r$ is the number of these
relations, then the switch takes $O(n(n+r))$ steps. Since $r<n^2$, this
is $O(n^3)$, a polynomial in~$n$; this
gives~(a), and with Proposition~\ref{prop:test} also~(b). Finally, an
injection from a set with $a_{k-1}a_{k+1}$ elements into a set with
$a_k^2$ elements exists only if $a_{k-1}a_{k+1}\le a_k^2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sharpP}]
An input consists of the poset~$P$, given by the list of its elements
and the list of all pairs $(u,v)$ with $u<v$, the element~$x$, and the
number~$k$. In particular, $n$ is at most the length of the input. If a
string of bits is not a valid input of this kind, the verifier rejects
every certificate. A certificate is a pair $(U,V)$ of words in the
elements of~$P$, written down as a string of bits whose length is a fixed
polynomial in the length of the input. Different pairs are written as
different strings, and strings that do not encode a pair of words are
rejected. The verifier first checks that $U$ and~$V$ are linear
extensions of~$P$ with $x$ in position~$k$, and rejects if they are not.
Then it runs the switch on $(U\blank,\,\blank V)$ with the initial
mark~$x$. To make the run definite, it chooses in step~3 the first
violated relation in the given list. It accepts if the blank is not in
the first column of the top row of the output, or not in the last column
of the bottom row; otherwise it rejects. By
Theorem~\ref{thm:switch}(a), the output does not depend on the rule that
is used in step~3. By Proposition~\ref{prop:test}, the verifier accepts
exactly the certificates that encode missed pairs, one for each missed
pair. Their number is
$|\EP_k\times\EP_k|-|\EP_{k-1}\times\EP_{k+1}|=\df(P,x,k)$, because $\Phi$
is an injection. The verifier runs in polynomial time by the proof of
Theorem~\ref{thm:main}.
\end{proof}

\section{The cases of equality}\label{sec:equality}

When is Stanley's inequality an equality? Shenfeld and van Handel
answered this question. We state the part of their theorem that concerns
us in the language of words. The \emph{neighbors} of~$x$ in a word are the
letters directly to its left and to its right.

\begin{theorem}[Shenfeld and van Handel {\cite[Theorem~15.3]{SvH}}]
\label{thm:equality}
Let $1<k<n$, and suppose that $a_k>0$. Then the following conditions are
equivalent.
\begin{enumerate}
\item[(a)] $a_k^2=a_{k-1}a_{k+1}$.
\item[(b)] $a_{k-1}=a_k=a_{k+1}$.
\item[(c)] In every word of~$\EP_k$, both neighbors of~$x$ are
incomparable with~$x$.
\end{enumerate}
\end{theorem}

The theorem in~\cite{SvH} contains a fourth equivalent condition, which
can be checked in polynomial time; we do not need it here.

The implications (c)$\Rightarrow$(b)$\Rightarrow$(a) are elementary, and
we include them for completeness. The implication
(a)$\Rightarrow$(c) is the hard one. In~\cite{SvH} it is proved by a
study of the extremal cases of the Aleksandrov--Fenchel inequality, and
in~\cite{CP1} by linear algebra. With the test of
Proposition~\ref{prop:test} at hand, the proof is short: When (c)~fails,
we write down a missed pair. Figure~\ref{fig:test}(b) shows such a pair.

\begin{proof}
(c)$\Rightarrow$(b). In a word of~$\EP_k$, let $x$ change places with its
left neighbor. By~(c) the two letters are incomparable, so the result is
a linear extension, and it belongs to~$\EP_{k-1}$. This map is
one-to-one, so $a_{k-1}\ge a_k$. In the same way $a_{k+1}\ge a_k$.
Together with Stanley's inequality we get
$a_k^2\ge a_{k-1}a_{k+1}\ge a_k^2$. So $a_{k-1}a_{k+1}=a_k^2$, and since
both factors are at least $a_k>0$, both are equal to~$a_k$.

(b)$\Rightarrow$(a). Substitute.

(a)$\Rightarrow$(c). Suppose that (c) fails. We will exhibit a pair in
$\EP_k\times\EP_k$ that is missed by~$\Phi$. Then
$\df(P,x,k)>0$, and (a)~fails. In a linear extension, a left neighbor
of~$x$ that is comparable with~$x$ is smaller than~$x$, and a right
neighbor that is comparable with~$x$ is larger. So there are two cases.

\emph{First case: In some word $V\in\EP_k$, the left neighbor~$f$ of~$x$
satisfies $f<x$.} Let $I$ be the set of all letters~$v$ with $v\le f$.
Let $U$ be the word that consists of the letters of~$I$, in the order in
which they occur in~$V$, followed by all other letters, again in the order
in which they occur in~$V$. Then $U$ is a linear extension of~$P$: If
$u<v$ and $v\in I$, then $u\in I$, so the rearrangement never moves a
letter in front of a smaller one. All letters of~$I$ are in the first
$k-1$ positions of~$V$, because they are equal to~$f$ or smaller
than~$f$. So only these positions are rearranged, $x$ is still in
position~$k$, and $U\in\EP_k$. The letter~$f$ is the last letter of~$I$
in~$V$, so it is in position~$|I|$ of~$U$. (In
Figure~\ref{fig:test}(b) we have $V=baxyc$, $f=a$, $I=\{a\}$, and
$U=abxyc$.)

Now test the pair $(U,V)$. By Remark~\ref{rem:slide}, the top row of the
first trial is the blank followed by the word~$V$ in which $x$ has
changed places with~$f$. There $f$ stands to the right of~$x$, so the
relation $f<x$ is violated, and $f$ is forced. Some run of the switch
marks~$f$ first, and by Theorem~\ref{thm:switch}(a) every run ends with
the same set of marks; so $f$ belongs to the final set. By
Theorem~\ref{thm:switch}(b), $f$ is in column~$|I|$ of the top row of the
output, as it is in~$U\blank$. That row is legal, so the $|I|-1$ letters
smaller than~$f$ stand to the left of~$f$. Hence the columns
$1,\dots,|I|$ are occupied by the letters of~$I$, the letter in column~$1$
is not the blank, and $(U,V)$ is missed by Proposition~\ref{prop:test}.

\emph{Second case: In some word $U\in\EP_k$, the right neighbor~$f$
of~$x$ satisfies $f>x$.} This is the mirror image of the first case. Let
$J$ be the set of all letters~$v$ with $v\ge f$, and let $V$ be the word
that consists of the letters outside~$J$, in the order in which they
occur in~$U$, followed by the letters of~$J$, in the order in which they
occur in~$U$. All letters of~$J$ are in the positions $k+1,\dots,n$
of~$U$, so $V$ is a linear extension with $x$ in position~$k$, as before.
The letter~$f$ is the first letter of~$J$ in~$U$; so it is in
position~$n+1-|J|$ of~$V$ and in column~$n+2-|J|$ of the row~$\blank V$.
By Remark~\ref{rem:slide}, the bottom row of the first trial is the
word~$U$ in which $x$ has changed places with~$f$, followed by the blank.
There $f$ stands to the left of~$x$, so the relation $x<f$ is violated,
and $f$ is forced. As in the first case, $f$ belongs to the final set of
marks, and it keeps its column in the bottom row of the output. The $|J|-1$ letters larger
than~$f$ stand to its right. Hence the columns $n+2-|J|,\dots,n+1$ are
occupied by the letters of~$J$, the letter in the last column is not the
blank, and $(U,V)$ is missed.
\end{proof}

Each case of this proof exhibits one missed pair.
Theorem~\ref{thm:bound} and Remark~\ref{rem:mirror} exhibit a whole
family of them, and so give a lower bound for the defect.

\section{Which pairs are missed}\label{sec:missed}

Proposition~\ref{prop:missed} recognizes a missed pair by running the
switch and looking at the marks. In this section we describe the missed
pairs by a picture that is fixed once the two words are given: Nothing is
exchanged, and no row is built. This is the content of
Theorem~\ref{thm:missedintro}, which is proved in
Section~\ref{ss:rect}. We then give a certificate that shows that a pair
is missed, and a lower bound for the defect. Unlike the other
applications of the Switch Lemma in this paper, this section uses the
coordinates of Section~\ref{sec:proof} once more, in
Lemma~\ref{lem:rect}.

Throughout this section, $(U,V)$ is a pair in $\EP_k\times\EP_k$, and $C$
is the final set of marks of the switch on $(U\blank,\,\blank V)$ with the
initial mark~$x$. We call the first letter of~$U$ and the last letter
of~$V$ the \emph{end letters}; they are different from~$x$, because
$1<k<n$. By Proposition~\ref{prop:missed}, the pair $(U,V)$ is missed if
and only if $C$ contains an end letter. For a letter~$z$ of~$P$ we write
$U(z)$ and $V(z)$ for its positions in the words $U$ and~$V$.

\subsection{Two rectangles}\label{ss:rect}
Plot every letter~$z$ of~$P$ at the point $(U(z),V(z))$ of the plane, as
in Figure~\ref{fig:plot}. For a relation $u<v$ of~$P$, consider the point
$(U(v),V(u))$, and let
\begin{align*}
   L_{uv}&=\{z:\ U(z)<U(v)\ \text{ and }\ V(z)>V(u)\},\\
   R_{uv}&=\{z:\ U(z)>U(v)\ \text{ and }\ V(z)<V(u)\}
\end{align*}
be the sets of letters that are plotted strictly to the upper left and
strictly to the lower right of this point. These are the sets of
Theorem~\ref{thm:missedintro}: A letter is in~$L_{uv}$ if it is to the
left of~$v$ in~$U$ and to the right of~$u$ in~$V$. Neither set contains
$u$ or~$v$, because $u$ is to the left of~$v$ in both words. Both sets
are determined by $U$, $V$, and the relation; they have nothing to do
with marks.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \fill[hatch] (0.351,1.560) rectangle (2.340,4.329);
  \fill[dots] (2.340,0.351) rectangle (4.329,1.560);
  \draw[line width=0.5pt,densely dashed] (0.351,1.560)--(4.329,1.560);
  \draw[line width=0.5pt,densely dashed] (2.340,0.351)--(2.340,4.329);
  \draw[line width=0.6pt] (0.351,0.351) rectangle (4.329,4.329);
  \node[lab,fill=white,inner sep=1.5pt,font=\small] at (1.306,3.978) {$L_{ax}$};
  \node[lab,right,font=\small] at (4.391,0.956) {$R_{ax}$};
  \draw[line width=0.5pt] (0.780,0.351)--(0.780,0.257);
  \node[below=2pt,font=\footnotesize] at (0.780,0.273) {$1$};
  \draw[line width=0.5pt] (0.351,0.780)--(0.257,0.780);
  \node[left=2pt,font=\footnotesize] at (0.273,0.780) {$1$};
  \draw[line width=0.5pt] (1.560,0.351)--(1.560,0.257);
  \node[below=2pt,font=\footnotesize] at (1.560,0.273) {$2$};
  \draw[line width=0.5pt] (0.351,1.560)--(0.257,1.560);
  \node[left=2pt,font=\footnotesize] at (0.273,1.560) {$2$};
  \draw[line width=0.5pt] (2.340,0.351)--(2.340,0.257);
  \node[below=2pt,font=\footnotesize] at (2.340,0.273) {$3$};
  \draw[line width=0.5pt] (0.351,2.340)--(0.257,2.340);
  \node[left=2pt,font=\footnotesize] at (0.273,2.340) {$3$};
  \draw[line width=0.5pt] (3.120,0.351)--(3.120,0.257);
  \node[below=2pt,font=\footnotesize] at (3.120,0.273) {$4$};
  \draw[line width=0.5pt] (0.351,3.120)--(0.257,3.120);
  \node[left=2pt,font=\footnotesize] at (0.273,3.120) {$4$};
  \draw[line width=0.5pt] (3.900,0.351)--(3.900,0.257);
  \node[below=2pt,font=\footnotesize] at (3.900,0.273) {$5$};
  \draw[line width=0.5pt] (0.351,3.900)--(0.257,3.900);
  \node[left=2pt,font=\footnotesize] at (0.273,3.900) {$5$};
  \node[font=\small] at (2.340,-0.546) {position in $U$};
  \node[font=\small,rotate=90] at (-0.507,2.340) {position in $V$};
  \node[font=\small] at (2.340,4.680) {(a)};
  \node[pinhead] (aa) at (0.780,1.560) {$a$};
  \node[pinhead] (ax) at (2.340,2.340) {$x$};
  \node[pinhead] (ay) at (3.120,3.120) {$y$};
  \node[pinhead,fill=white,line width=0.5pt] (ab) at (1.560,0.780) {$b$};
  \node[pinhead,fill=white,line width=0.5pt] (ac) at (3.900,3.900) {$c$};
  \draw[white,line width=2.6pt] (ax) to (aa);
  \draw[flow] (ax) to (aa);
  \draw[white,line width=2.6pt] (ax) to (ay);
  \draw[flow] (ax) to (ay);
  \fill[hatch] (7.651,1.560) rectangle (10.420,4.329);
  \fill[dots] (10.420,0.351) rectangle (11.629,1.560);
  \draw[line width=0.5pt,densely dashed] (7.651,1.560)--(11.629,1.560);
  \draw[line width=0.5pt,densely dashed] (10.420,0.351)--(10.420,4.329);
  \draw[line width=0.6pt] (7.651,0.351) rectangle (11.629,4.329);
  \node[lab,fill=white,inner sep=1.5pt,font=\small] at (8.997,3.978) {$L_{ax}$};
  \node[lab,right,font=\small] at (11.691,0.956) {$R_{ax}$};
  \draw[line width=0.5pt] (8.080,0.351)--(8.080,0.257);
  \node[below=2pt,font=\footnotesize] at (8.080,0.273) {$1$};
  \draw[line width=0.5pt] (7.651,0.780)--(7.557,0.780);
  \node[left=2pt,font=\footnotesize] at (7.573,0.780) {$1$};
  \draw[line width=0.5pt] (8.860,0.351)--(8.860,0.257);
  \node[below=2pt,font=\footnotesize] at (8.860,0.273) {$2$};
  \draw[line width=0.5pt] (7.651,1.560)--(7.557,1.560);
  \node[left=2pt,font=\footnotesize] at (7.573,1.560) {$2$};
  \draw[line width=0.5pt] (9.640,0.351)--(9.640,0.257);
  \node[below=2pt,font=\footnotesize] at (9.640,0.273) {$3$};
  \draw[line width=0.5pt] (7.651,2.340)--(7.557,2.340);
  \node[left=2pt,font=\footnotesize] at (7.573,2.340) {$3$};
  \draw[line width=0.5pt] (10.420,0.351)--(10.420,0.257);
  \node[below=2pt,font=\footnotesize] at (10.420,0.273) {$4$};
  \draw[line width=0.5pt] (7.651,3.120)--(7.557,3.120);
  \node[left=2pt,font=\footnotesize] at (7.573,3.120) {$4$};
  \draw[line width=0.5pt] (11.200,0.351)--(11.200,0.257);
  \node[below=2pt,font=\footnotesize] at (11.200,0.273) {$5$};
  \draw[line width=0.5pt] (7.651,3.900)--(7.557,3.900);
  \node[left=2pt,font=\footnotesize] at (7.573,3.900) {$5$};
  \node[font=\small] at (9.640,-0.546) {position in $U$};
  \node[font=\small,rotate=90] at (6.793,2.340) {position in $V$};
  \node[font=\small] at (9.640,4.680) {(b)};
  \node[pinhead] (ba) at (8.080,1.560) {$a$};
  \node[pinhead] (bx) at (10.420,3.120) {$x$};
  \node[pinhead] (bb) at (9.640,2.340) {$b$};
  \node[pinhead,fill=white,line width=0.5pt] (bc) at (8.860,0.780) {$c$};
  \node[pinhead,fill=white,line width=0.5pt] (bd) at (11.200,3.900) {$d$};
  \draw[white,line width=2.6pt] (bx) to (bb);
  \draw[flow] (bx) to (bb);
  \draw[white,line width=2.6pt] (bx) to[bend right=28] (ba);
  \draw[flow] (bx) to[bend right=28] (ba);
  \draw[white,line width=2.6pt] (bb) to (ba);
  \draw[flow] (bb) to (ba);
\end{tikzpicture}
\caption{Two missed pairs, with every letter~$z$ plotted at the point
$(U(z),V(z))$. The dashed lines meet at the point $(U(x),V(a))$ of the
relation $a<x$. The hatched rectangle holds the letters of~$L_{ax}$, and
the dotted rectangle those of~$R_{ax}$; letters on the dashed lines, such
as $a$ and~$x$, belong to neither. The shaded letters are the final marks
of the switch. With the arrows they form a certificate graph
(Theorem~\ref{thm:graph}). (a)~The running example, with $U=abxyc$ and
$V=baxyc$ as in Figure~\ref{fig:test}(b). Both rectangles are empty. (b)~The poset of Example~\ref{ex:beyond}, with the letters $a,b,x,c,d$
and the relations $a<x$ and $b<x$ only, for $k=4$, $U=acbxd$, and
$V=cabxd$. Here $L_{ax}=\{b\}$, and the
letter~$a$ needs the two parents $x$ and~$b$.}
\label{fig:plot}
\end{figure}

\begin{definition}[Admissible sets]\label{def:admissible}
A set~$F$ of letters \emph{splits} a relation $u<v$ if it contains
exactly one of the letters $u$ and~$v$. A set~$F$ of letters of~$P$ that
does not contain~$x$ is \emph{admissible} if every relation $u<v$ that
it splits satisfies
\[
     |F\cap L_{uv}|\ >\ |R_{uv}|.
\]
\end{definition}

So a set~$F$ that does not contain~$x$ fails to be admissible exactly
when it splits some relation $u<v$ with
\begin{equation}\label{eq:rect}
     |F\cap L_{uv}|\ \le\ |R_{uv}|.
\end{equation}
This is the property in Theorem~\ref{thm:missedintro}. Note that the
left side of~\eqref{eq:rect} counts only letters of~$F$, while the right
side counts all letters in the rectangle. The link with the switch is the
following lemma, in which $F$ is the set of unmarked letters.

\begin{lemma}[Violations and rectangles]\label{lem:rect}
Let $M$ be a reachable set of marks of the switch on
$(U\blank,\,\blank V)$ with the initial mark~$x$, and let $F$ be the set
of letters of~$P$ that are not in~$M$. Let $u<v$ be a relation with
exactly one letter in~$M$. Then the relation is violated in the trial
exchange with marks~$M$ if and only if~\eqref{eq:rect} holds.
\end{lemma}

\begin{proof}
The rows are $A=U\blank$ and $B=\blank V$. The blank is unmarked. It is
to the right of every letter of~$P$ in~$A$ and to the left of every
letter of~$P$ in~$B$. So for a letter~$z$ of~$P$,
Definition~\ref{def:coords} gives
\begin{align*}
   p_M(z)&=\bigl|\{w\in F: U(w)<U(z)\}\bigr|+\varepsilon(z),\\
   q_M(z)&=1+\bigl|\{w\in F: V(w)<V(z)\}\bigr|+\varepsilon(z),
\end{align*}
where $\varepsilon(z)=\half$ if $z\in F$ and $\varepsilon(z)=0$
otherwise. Put
\[
   X=\{w\in F: U(w)<U(v)\}\qquad\text{and}\qquad
   Y=\{w\in F: V(w)\le V(u)\}.
\]
Then $p_M(v)=|X|+\varepsilon(v)$. The set~$Y$ contains~$u$ exactly when
$u\in F$, that is, when $2\varepsilon(u)=1$. So the number of letters
$w\in F$ with $V(w)<V(u)$ is $|Y|-2\varepsilon(u)$, and
$q_M(u)=1+|Y|-\varepsilon(u)$. Since exactly one of $u$ and~$v$ is
in~$F$, we have $\varepsilon(u)+\varepsilon(v)=\half$, and therefore
\[
   p_M(v)-q_M(u)=|X|-|Y|-\half .
\]
The letters of~$X$ that are not in~$Y$ are exactly the letters of
$F\cap L_{uv}$. A letter~$w$ of~$Y$ that is not in~$X$ satisfies
$V(w)\le V(u)$ and $U(w)\ge U(v)$. It is not~$u$, because $U(u)<U(v)$,
and it is not~$v$, because $V(v)>V(u)$. So both inequalities are strict,
and $w$ is a letter of $F\cap R_{uv}$. In the other direction, every
letter of $F\cap R_{uv}$ is in~$Y$ and not in~$X$. Hence
\begin{equation}\label{eq:rectid}
   p_M(v)-q_M(u)=|F\cap L_{uv}|-|F\cap R_{uv}|-\half .
\end{equation}

The set~$M$ is reachable, so it satisfies the invariant~\eqref{eq:inv}
by Proposition~\ref{prop:forced}(i). By the crossing criterion
(Lemma~\ref{lem:cross}), the relation is violated if and only if
$p_M(v)\le q_M(u)$. By~\eqref{eq:rectid} this means that
$|F\cap L_{uv}|\le|F\cap R_{uv}|$, since both numbers are integers.

If the relation is violated, then
$|F\cap L_{uv}|\le|F\cap R_{uv}|\le|R_{uv}|$, which
is~\eqref{eq:rect}. Suppose now that it is not violated, so that
$p_M(v)>q_M(u)$. We claim that no letter of~$R_{uv}$ is marked. Indeed, a
marked letter~$e$ of~$R_{uv}$ is to the right of~$v$ in~$A$ and to the
left of~$u$ in~$B$. By Lemma~\ref{lem:order}(i) and the invariant this
gives $p_M(v)\le p_M(e)\le q_M(e)\le q_M(u)$, a contradiction. So
$R_{uv}\subseteq F$, and~\eqref{eq:rectid} becomes
$|F\cap L_{uv}|-|R_{uv}|-\half>0$. Hence~\eqref{eq:rect} fails.
\end{proof}

\begin{theorem}[The marks, without the switch]\label{thm:largest}
The set of letters of~$P$ that are not in~$C$ is admissible, and it
contains every admissible set.
\end{theorem}

\begin{proof}
Let $F_{\max}$ be the set of letters of~$P$ that are not in~$C$. It does
not contain~$x$. The set~$C$ is reachable, and no relation is violated in
the trial exchange with marks~$C$. By Lemma~\ref{lem:rect}, no relation
that is split by~$F_{\max}$ satisfies~\eqref{eq:rect}. So $F_{\max}$ is
admissible.

Now let $F_0$ be an admissible set, and suppose that some letter
of~$F_0$ belongs to~$C$. Consider a run of the switch. It ends with the
marks~$C$, so every letter of~$C$ other than~$x$ is marked at some step.
Let $f$ be the first letter of~$F_0$ that is marked in this run. Let $M$
be the set of marks just before, and let $F$ be the set of letters
of~$P$ that are not in~$M$. The set~$M$ consists of~$x$ and of letters
that were marked before~$f$, and none of these is in~$F_0$; so
$F_0\subseteq F$. The letter~$f$ is forced at~$M$ by a violated relation
$u<v$. Its other letter is in~$M$, hence not in~$F_0$; so $F_0$ splits
this relation. By Lemma~\ref{lem:rect},
\[
    |F_0\cap L_{uv}|\ \le\ |F\cap L_{uv}|\ \le\ |R_{uv}|.
\]
This contradicts the admissibility of~$F_0$. Hence
$F_0\subseteq F_{\max}$.
\end{proof}

The second half of this proof is the place where it matters that the
right side of~\eqref{eq:rect} counts all letters: The inequality survives
when $F$ is replaced by a smaller set that still splits the relation.

\begin{proof}[Proof of Theorem~\ref{thm:missedintro}]
By Proposition~\ref{prop:missed}, the pair $(U,V)$ lies in the image
of~$\Phi$ if and only if neither end letter is in~$C$. By
Theorem~\ref{thm:largest}, this is the case if and only if some
admissible set contains both end letters. So the pair is missed if and
only if no set~$F$ that contains both end letters, and not~$x$, is
admissible; that is, if and only if every such set splits some relation
$u<v$ with~\eqref{eq:rect}.
\end{proof}

A single admissible set that contains both end letters therefore shows
that a pair lies in the image.

\begin{remark}[Covers suffice]\label{rem:covers}
In Definition~\ref{def:admissible} and in
Theorem~\ref{thm:missedintro} it is enough to consider covers. Indeed,
suppose that $F$ splits a relation $u<v$ with~\eqref{eq:rect}. Choose
letters $u=w_0\lessdot w_1\lessdot\dots\lessdot w_m=v$. Since $F$
contains exactly one of $w_0$ and~$w_m$, it splits one of these covers,
say $w_{j-1}\lessdot w_j$. Now $u\le w_{j-1}$ and $w_j\le v$, so
$U(w_j)\le U(v)$ and $V(w_{j-1})\ge V(u)$. Therefore the set~$L$ of this
cover is contained in~$L_{uv}$, and its set~$R$ contains~$R_{uv}$.
So~\eqref{eq:rect} holds for the cover $w_{j-1}\lessdot w_j$ as well.
\end{remark}

\subsection{A certificate for a miss}
Theorem~\ref{thm:missedintro} speaks about all sets~$F$, and there may be
exponentially many of them. A miss can also be shown by a single small
object. For a relation $u<v$ put
\[
     \theta_{uv}=\max\{0,\ U(v)-V(u)-1\}.
\]
Let $X'$ be the set of the $U(v)-1$ letters that are to the left of~$v$
in~$U$, and let $Y'$ be the set of the $V(u)$ letters that are not to the
right of~$u$ in~$V$. As in the proof of Lemma~\ref{lem:rect}, the letters
of~$X'$ that are not in~$Y'$ are the letters of~$L_{uv}$, and the letters
of~$Y'$ that are not in~$X'$ are the letters of~$R_{uv}$. So
$|L_{uv}|-|R_{uv}|=U(v)-1-V(u)$. Since
$|F\cap L_{uv}|=|L_{uv}|-|L_{uv}\setminus F|$, inequality~\eqref{eq:rect}
says that $|L_{uv}\setminus F|\ge U(v)-1-V(u)$. The left side is never
negative, so~\eqref{eq:rect} can be rewritten as
\begin{equation}\label{eq:need}
     |L_{uv}\setminus F|\ \ge\ \theta_{uv}.
\end{equation}

For the switch this means the following. Let $F$ be the set of unmarked
letters at some moment, and let $u<v$ be a relation with exactly one
marked letter. If at least $\theta_{uv}$ letters of~$L_{uv}$ are marked,
then the relation is violated (Lemma~\ref{lem:rect}), and its unmarked
letter is forced. The arrows of the following graph record this: An arrow
from~$w$ to~$z$ says that the mark on~$w$ helps to force~$z$. In a
directed graph, a \emph{parent} of a vertex~$z$ is a vertex with an arrow
to~$z$.

\begin{theorem}[Certificate graph]\label{thm:graph}
The pair $(U,V)$ is missed by~$\Phi$ if and only if there is a directed
graph without directed cycles, whose vertices are letters of~$P$, with
the following properties.
\begin{enumerate}
\item[(i)] The letter~$x$ is a vertex, and so is at least one of the two
end letters.
\item[(ii)] For every vertex~$z$ other than~$x$ there are a parent~$w$
of~$z$ and a cover $u\lessdot v$ such that $z$ and~$w$ are the two letters
of this cover, in either order, and at least $\theta_{uv}$ parents of~$z$
are in~$L_{uv}$.
\end{enumerate}
\end{theorem}

We call such a graph a \emph{certificate graph}. It has at most
$n$~vertices, and the two properties can be checked directly from $P$,
$U$, and~$V$. The parents in~$L_{uv}$ are different from~$w$, because
$L_{uv}$ contains neither $u$ nor~$v$. In a certificate graph, $x$ has
no parent: Some vertex has no parent, because there are no directed
cycles, and by~(ii) it can only be~$x$.

\begin{proof}
Suppose first that a certificate graph exists, and let $F$ be a set that
contains both end letters and not~$x$. At least one vertex of the graph
is in~$F$. Among the vertices in~$F$, choose one, say~$z$, that has no
parent in~$F$; this is possible because there are no directed cycles.
Then $z\ne x$. Let $w$ and $u\lessdot v$ be as in~(ii). The set~$F$
contains $z$ and not~$w$, so it splits the cover $u\lessdot v$. The
$\theta_{uv}$ parents of~$z$ in~$L_{uv}$ are not in~$F$,
so~\eqref{eq:need} holds, and with it~\eqref{eq:rect}. Since $F$ was
arbitrary, the pair is missed by Theorem~\ref{thm:missedintro}.

Conversely, suppose that the pair is missed. Consider all graphs that
have no directed cycles, contain the vertex~$x$, and satisfy~(ii); the
graph with the single vertex~$x$ is one of them. Choose one with as many
vertices as possible, and let $D$ be its set of vertices. Suppose that
$D$ contains no end letter. Then the set~$F$ of letters outside~$D$
contains both end letters and not~$x$. By
Theorem~\ref{thm:missedintro} and Remark~\ref{rem:covers}, it splits a
cover $u\lessdot v$ with~\eqref{eq:rect}, that is, with
$|D\cap L_{uv}|\ge\theta_{uv}$ by~\eqref{eq:need}. One of $u$ and~$v$ is
in~$D$, and the other one is not. Add the other one as a new vertex, with
arrows from the first one and from $\theta_{uv}$ letters of
$D\cap L_{uv}$. The new vertex has no outgoing arrows, so there are still
no directed cycles, and (ii)~holds for it. This contradicts the choice of
the graph. Hence $D$ contains an end letter, and the graph is a
certificate graph.
\end{proof}

\begin{remark}[The certificate graph and the switch]\label{rem:greedy}
A certificate graph need not be guessed. Start with the single
vertex~$x$, and add a letter together with its arrows as long as
property~(ii) allows it. Let $D$ be the set of vertices at the end. We
claim that $D=C$. The set of letters outside~$D$ splits no cover
with~\eqref{eq:rect}, because the search has stopped. So it is admissible
by Remark~\ref{rem:covers}, and $C\subseteq D$ by
Theorem~\ref{thm:largest}. Conversely, suppose that some letter of~$D$ is
not in~$C$, and let $z$ be the first such letter that was added. Its
parents were added earlier, so they are in~$C$. Let $u\lessdot v$ be the
cover in~(ii). The set of letters outside~$C$ contains $z$ and not the
other letter of the cover, and at least $\theta_{uv}$ letters of~$L_{uv}$
are in~$C$. By~\eqref{eq:need} this set splits a cover
with~\eqref{eq:rect}, which contradicts Theorem~\ref{thm:largest}. So the
greedy search ends with exactly the final marks of the switch as its
vertices. It is the switch, carried out in the fixed picture of the two
words instead of by trial exchanges.
\end{remark}

\subsection{Two examples}

\begin{example}[The running example]\label{ex:rule}
Let $k=3$ in the running example. Which pairs have a certificate graph?
The letters $b$ and~$c$ belong to no cover, so they cannot be vertices.
The covers are $a\lessdot x$ and $x\lessdot y$. The set $L_{ax}$ consists
of letters to the left of~$x$ in~$U$ and to the right of~$a$ in~$V$; so
it contains none of $a$, $x$, and~$y$, and a vertex~$a$ cannot have any
parent in it. So $a$ can be a vertex only if $\theta_{ax}=0$; and if
$\theta_{ax}=0$, the single arrow from $x$ to~$a$ satisfies~(ii). Now
$U(x)=3$ and $V(a)\le2$, so $\theta_{ax}=2-V(a)$, and $\theta_{ax}=0$
means that $V(a)=2$: The letter~$a$ is the left neighbor of~$x$ in~$V$. In the same way, $y$ can be a vertex if and only if
$\theta_{xy}=U(y)-4$ is zero, that is, if and only if $U(y)=4$. The letter~$y$ is
never the first letter of~$U$, and $a$ is never the last letter of~$V$.
So the pair $(U,V)$ is missed if and only if
\[
   \text{$U$ begins with $a$ and $V(a)=2$,}\qquad\text{or}\qquad
   \text{$V$ ends with $y$ and $U(y)=4$.}
\]
Each of the two conditions holds for $4\cdot4$ pairs, and both hold for
$2\cdot2$ pairs. This gives the $16+16-4=28$ missed pairs of
Figure~\ref{fig:grid}, and it explains the pattern of that figure.
Figure~\ref{fig:plot}(a) shows one of these pairs.
\end{example}

\begin{example}[A letter beyond the neighbor of~$x$]\label{ex:beyond}
Let $P$ have the letters $a,b,x,c,d$ and only the relations $a<x$ and
$b<x$. Take $k=4$, $U=acbxd$, and $V=cabxd$, as in
Figure~\ref{fig:plot}(b). Here $\theta_{bx}=0$, but $\theta_{ax}=1$ and
$L_{ax}=\{b\}$. The three arrows from $x$ to~$b$, from $x$ to~$a$, and
from $b$ to~$a$ form a certificate graph, and it contains the first
letter~$a$ of~$U$. So the pair is missed, although the left neighbor
of~$x$ in~$V$ is not~$a$ but~$b$. In terms of the switch: The first trial
violates only the relation $b<x$, and $a$ becomes forced once $b$ is
marked.
\end{example}

\subsection{A lower bound for the defect}
The first case in the proof of Theorem~\ref{thm:equality} produced one
missed pair. There the word~$U$ began with the letters $v\le f$, where
$f$ was the left neighbor of~$x$ in~$V$. The description of this section
produces a whole family of missed pairs: In place of~$f$ we take any
letter~$w$ with $w\lessdot x$, and we allow further letters between $w$
and~$x$ in~$V$, as long as they are smaller than~$x$.

\begin{theorem}[Lower bound for the defect]\label{thm:bound}
For a letter~$w$ with $w\lessdot x$, let $I_w$ be the set of letters~$z$
with $z\le w$. Let $\alpha_w$ be the number of words $U\in\EP_k$ whose
first $|I_w|$ letters are the letters of~$I_w$. Let $\beta_w$ be the
number of words $V\in\EP_k$ in which all the letters in the positions
$V(w),V(w)+1,\dots,k-1$ are smaller than~$x$. Then
\[
     \df(P,x,k)\ \ge\ \sum_{w\lessdot x}\alpha_w\,\beta_w .
\]
\end{theorem}

\begin{proof}
Let $w\lessdot x$, let $U$ be a word that is counted by~$\alpha_w$, and
let $V$ be a word that is counted by~$\beta_w$. We show that $(U,V)$ is
missed. By Theorem~\ref{thm:missedintro} it is enough to show that every
set~$F$ that contains the first letter of~$U$, and not~$x$, splits a
relation with~\eqref{eq:rect}. Call the positions $V(w),\dots,k-1$
of~$V$ the \emph{block}.

\emph{First case: $F$ contains a letter of the block.} Let $z$ be the
last such letter in~$V$. Then $z<x$, and $F$ splits this relation. There
are $k-1-V(z)$ letters strictly between $z$ and~$x$ in~$V$. They belong
to the block and stand to the right of~$z$, the last letter of~$F$ in the
block; so they are not in~$F$. They are smaller than~$x$, so
they are to the left of~$x$ in~$U$. Hence they all belong to
$L_{zx}\setminus F$. Since $\theta_{zx}=k-1-V(z)$, this
is~\eqref{eq:need}.

\emph{Second case: $F$ contains no letter of the block.} Then
$w\notin F$. The first letter of~$U$ belongs to both $I_w$ and~$F$. Let
$z$ be the last letter of $F\cap I_w$ in~$V$. Then $z<w$, and $F$ splits
this relation. A letter of~$L_{zw}$ is to the left of~$w$ in~$U$, and $w$
is among the first $|I_w|$ letters of~$U$; so this letter belongs
to~$I_w$. It is
also to the right of~$z$ in~$V$, so it is not in~$F$. Hence
$F\cap L_{zw}$ is empty, and~\eqref{eq:rect} holds.

Finally, the pairs that we have found for different letters~$w$ are
different. Indeed, let $w_1\lessdot x$ and $w_2\lessdot x$, and suppose
that the letters of~$I_{w_1}$ and those of~$I_{w_2}$ both begin the same
word~$U$. Then one of the two sets contains the other, say
$I_{w_1}\subseteq I_{w_2}$. So $w_1\le w_2<x$, and $w_1=w_2$ because
$w_1\lessdot x$. Hence the number of missed pairs is at least the sum.
\end{proof}

\begin{remark}[The mirror image, and the cases of equality]
\label{rem:mirror}
The criterion of Theorem~\ref{thm:missedintro} has a symmetry. Replace
$P$ by the poset with the reversed order, $U$ by the word~$V$ read
backwards, and $V$ by the word~$U$ read backwards. Then $x$ is in
position $n+1-k$ of both new words. Every relation $u<v$ of~$P$ becomes
the relation $v<u$ of the reversed poset, and its two sets $L$ and~$R$,
computed from the new words, are again $L_{uv}$ and~$R_{uv}$. The two end
letters trade roles: The first letter of the new first word is the last
letter of~$V$, and the last letter of the new second word is the first
letter of~$U$. So the pair $(U,V)$ is missed if and only if the new pair
is missed for the reversed poset, with $x$ in position $n+1-k$.

Theorem~\ref{thm:bound} for the reversed poset therefore gives a second
family of missed pairs of~$P$, and with it a second lower bound for the
defect of~$P$. Its sum runs over the letters~$w$ with
$x\lessdot w$. For such a letter, the first factor is the number of words
$V\in\EP_k$ whose last letters are the letters~$z$ with $z\ge w$, and the
second factor is the number of words $U\in\EP_k$ in which all the letters
in the positions $k+1,\dots,U(w)$ are larger than~$x$.

If the left neighbor~$w$ of~$x$ in some word $V\in\EP_k$ is smaller
than~$x$, then $w\lessdot x$, because a letter between $w$ and~$x$ in
the order would stand between them in~$V$. The word~$V$ is counted by~$\beta_w$, and
the word~$U$ in the proof of Theorem~\ref{thm:equality} is counted
by~$\alpha_w$. So $\alpha_w\beta_w\ge1$. In the same way, a right
neighbor of~$x$ that is larger than~$x$ makes the second bound positive.
So Theorem~\ref{thm:bound} and its mirror image contain the implication
(a)$\Rightarrow$(c) of Theorem~\ref{thm:equality}. In the
running example with $k=3$, each of the two bounds is $4\cdot4=16$, and
by Example~\ref{ex:rule} the two families together are all $28$ missed
pairs.
\end{remark}

\begin{remark}[The bounds can be far from the defect]\label{rem:far}
Let $d\ge1$, and let $P$ have the $2d+2$ elements $w_1,\dots,w_d$,
$s_1,\dots,s_d$, $x$, and~$t$. Its relations are $w_1<\dots<w_d<x$,
$w_i<t$ and $s_i<t$ for all~$i$, and those that follow from these. Let
$k=2d+1$. In every linear extension, $t$ stands to the right of all the
letters $w_i$ and~$s_i$. If $x$ is in position $k$ or $k+1$, then $x$
and~$t$ fill the last two positions, and the letters $w_i$ and~$s_i$ fill
the first $2d$ positions, with $w_1,\dots,w_d$ in this order. So
$a_k=a_{k+1}=(2d)!/d!$. If $x$ is in position $k-1$, then $t$ is last and
one of the $d$~letters~$s_i$ is in position~$k$, so
$a_{k-1}=d\cdot(2d-1)!/d!=a_k/2$. Hence $\df(P,x,k)=a_k^2/2$.

No letter is larger than~$x$, so the bound of Remark~\ref{rem:mirror} is
an empty sum. The only letter~$w$ with $w\lessdot x$ is~$w_d$. A word is
counted by~$\alpha_{w_d}$ if it begins with $w_1\dots w_d$; there are
$d!$ such words in~$\EP_k$. A word is counted by~$\beta_{w_d}$ if $w_d$ is
the left neighbor of~$x$; there are $(2d-1)!/(d-1)!=a_k/2$ such words. So
the bound of Theorem~\ref{thm:bound} is $d!\cdot a_k/2$, and the defect
is larger than this by the factor $a_k/d!=\binom{2d}{d}$.
\end{remark}

\section{The rank inequality}\label{sec:rank}

The Switch Lemma asks only that $A(x)\le B(x)$. In
Section~\ref{sec:main} the two copies of~$x$ were in adjacent columns, and
the blank of the top row was in the first column; neither is needed. We
use this freedom to prove the rank inequality by an injection. The name
of the inequality comes from~\cite{V}; the \emph{rank} of~$x$ in a linear
extension is its position. As in Section~\ref{sec:main}, we use the padded
poset~$\Pb$ and the rows~$W\blank$.

\begin{figure}[!b]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \node[tile,hatch] at (0.000,0.000) {};
  \node[tile,hatch] at (0.660,0.000) {};
  \node[mtile] at (1.320,0.000) {$x$};
  \node[tile,hatch] at (1.980,0.000) {};
  \node[tile,hatch] at (2.640,0.000) {};
  \node[tile,hatch] at (3.300,0.000) {};
  \node[tile] at (3.960,0.000) {};
  \node[tile] at (4.620,0.000) {};
  \node[tile] at (5.280,0.000) {};
  \node[tile] at (0.000,-0.720) {};
  \node[tile] at (0.660,-0.720) {};
  \node[tile] at (1.320,-0.720) {};
  \node[tile] at (1.980,-0.720) {};
  \node[tile] at (2.640,-0.720) {};
  \node[mtile] at (3.300,-0.720) {$x$};
  \node[tile] at (3.960,-0.720) {};
  \node[tile] at (4.620,-0.720) {};
  \node[btile] at (5.280,-0.720) {};
  \node[font=\scriptsize] at (0.000,-1.350) {$1$};
  \node[font=\scriptsize] at (1.320,-1.350) {$i$};
  \node[font=\scriptsize] at (3.300,-1.350) {$j$};
  \node[font=\scriptsize] at (5.280,-1.350) {$n{+}1$};
  \node[tile] at (8.300,0.000) {};
  \node[tile] at (8.960,0.000) {};
  \node[mtile] at (9.620,0.000) {$x$};
  \node[tile] at (10.280,0.000) {};
  \node[tile] at (10.940,0.000) {};
  \node[tile] at (11.600,0.000) {};
  \node[tile] at (12.260,0.000) {};
  \node[tile] at (12.920,0.000) {};
  \node[btile] at (13.580,0.000) {};
  \node[tile,hatch] at (8.300,-0.720) {};
  \node[tile,hatch] at (8.960,-0.720) {};
  \node[tile,hatch] at (9.620,-0.720) {};
  \node[tile,hatch] at (10.280,-0.720) {};
  \node[tile,hatch] at (10.940,-0.720) {};
  \node[mtile] at (11.600,-0.720) {$x$};
  \node[tile] at (12.260,-0.720) {};
  \node[tile] at (12.920,-0.720) {};
  \node[tile] at (13.580,-0.720) {};
  \node[font=\scriptsize] at (8.300,-1.350) {$1$};
  \node[font=\scriptsize] at (9.620,-1.350) {$i$};
  \node[font=\scriptsize] at (11.600,-1.350) {$j$};
  \node[font=\scriptsize] at (13.580,-1.350) {$n{+}1$};
  \draw[flow] (5.83,-0.36)--(7.75,-0.36) node[midway,above=1pt,font=\small] {switch};
  \node[font=\small] at (2.64,0.75) {before};
  \node[font=\small] at (10.94,0.75) {after};
\end{tikzpicture}
\caption{The injection for the rank inequality, drawn for $n=8$, $i=3$,
and $j=6$. The shaded tile is~$x$, and the empty dashed tile is a blank
whose column is fixed. A hatched tile is a column that the other blank
may occupy. Before the switch, the top blank is in one of the first
$j$~columns. After the switch, the bottom blank is in one of the first
$j-1$~columns.}
\label{fig:rank}
\end{figure}

\needspace{7\baselineskip}
\begin{theorem}[Rank inequality; Virtanen~\cite{V}]\label{thm:rank}
Put $a_0=0$. For $1\le i<j\le n$,
\[
   (j-1)\,a_i\,a_{j-1}\ \ge\ \bigl((i-1)\,a_{i-1}+(j-i)\,a_i\bigr)\,a_j .
\]
\end{theorem}

The inequality was conjectured by Chan and Pak
\cite[Conjecture~10.4]{CP2}, and it implies Stanley's inequality
\cite[Proposition~10.6]{CP2}. In the running example, with $i=3$ and
$j=4$, it reads $3\cdot8\cdot8\ge(2\cdot6+1\cdot8)\cdot6$, that is,
$192\ge120$. Virtanen's proof is not an injection
(Section~\ref{ss:history}). The switch gives one.

\begin{theorem}[An injection for the rank inequality]\label{thm:rankinj}
Let $1\le i<j\le n$. There is an explicit injection from a set with
$\bigl((i-1)a_{i-1}+(j-i)a_i\bigr)a_j$ elements into a set with
$(j-1)a_ia_{j-1}$ elements, and its image can be recognized in time
polynomial in~$n$. In particular, Theorem~\ref{thm:rank} follows, and the
difference of the two sides of the rank inequality, as a function of
$(P,x,i,j)$, belongs to~$\shp$.
\end{theorem}

\begin{proof}
We work with rows of the poset~$\Pb$ and the initial mark~$x$; see
Figure~\ref{fig:rank}.

\emph{The domain.} Consider the pairs of legal rows $(S,\,\Wb\blank)$ in
which $\Wb\in\EP_j$, the letter~$x$ is in column~$i$ of~$S$, and the blank
of~$S$ is in one of the columns $1,\dots,j$. The blank cannot be in
column~$i$. If it is in one of the $i-1$ columns to the left of~$x$, then
erasing it leaves a word of~$\EP_{i-1}$, and every word of~$\EP_{i-1}$
arises in this way, once for each of these columns. If it is in one of
the $j-i$ columns $i+1,\dots,j$, then erasing it leaves a word of~$\EP_i$,
and every word of~$\EP_i$ arises once for each of these columns. So the
number of these pairs is $\bigl((i-1)a_{i-1}+(j-i)a_i\bigr)a_j$, which is
the right side of the inequality. (For $i=1$ there are no columns to the
left of~$x$, in accordance with $a_0=0$.)

\emph{The target.} Consider the pairs of legal rows $(U\blank,\,T)$ in
which $U\in\EP_i$, the letter~$x$ is in column~$j$ of~$T$, and the blank
of~$T$ is in one of the columns $1,\dots,j-1$. Erasing that blank leaves
a word of~$\EP_{j-1}$, and every word of~$\EP_{j-1}$ arises once for each
of these columns. So the number of these pairs is $(j-1)a_ia_{j-1}$, the
left side of the inequality.

\emph{The map.} A pair $(S,\,\Wb\blank)$ of the domain
satisfies~\eqref{eq:hyp}, because $i<j$. Let $(S',B')$ be the
output of the switch. The blank is unmarked. By
Theorem~\ref{thm:switch}(d), its column in~$S'$ is at least its column
in~$\Wb\blank$, which is $n+1$; so $S'=U\blank$, and $U\in\EP_i$ because
$x$ keeps its column~$i$. Also by~(d), the column of the blank in~$B'$
is at most its column in~$S$, which is at most~$j$. It is not~$j$, because
$x$ is in column~$j$ of~$B'$. So $(S',B')$ belongs to the target. The map
is an injection by Theorem~\ref{thm:switch}(c).

\emph{The image.} A pair of the target satisfies~\eqref{eq:hyp} as well,
so the switch may be applied to it. We claim that it lies in the image if
and only if the switch sends it to a pair of the domain. If it is the
image of a pair of the domain, the switch sends it back to that pair, by
Theorem~\ref{thm:switch}(c). Conversely, if the switch sends it to a
pair of the domain, then the switch sends that pair back to it, again
by~(c); so it lies in the image. The output of the switch belongs to the
domain if and only if its bottom blank is in the last column and its top
blank is in one of the first $j$~columns; the conditions on~$x$ hold by
Theorem~\ref{thm:switch}(b). This can be checked in polynomial time, and
membership in~$\shp$ follows as in the proof of
Corollary~\ref{cor:sharpP}.
\end{proof}

\section{Remarks and open questions}\label{sec:remarks}

\subsection{Further elements in fixed positions}\label{ss:generalized}
Stanley's theorem in~\cite{S} is more general than
Theorem~\ref{thm:stanley}. In the form in which it is used
in~\cite{CP3}, further elements $z_1,\dots,z_m$ of~$P$ are held in fixed
positions $\ell_1,\dots,\ell_m$ in all the linear extensions that are
counted. Let $N_k$ denote the number of these linear extensions with $x$
in position~$k$. The \emph{generalized Stanley inequality} says that
$N_k^2\ge N_{k-1}N_{k+1}$ whenever $k$ is not one of the positions
$\ell_1,\dots,\ell_m$. Theorem~\ref{thm:stanley} is the case $m=0$.
(The number of fixed elements, our~$m$, is called~$k$ in~\cite{CP3}.)

What is known about the defect $N_k^2-N_{k-1}N_{k+1}$ depends on~$m$.
For $m=0$ it is in~$\shp$, by Corollary~\ref{cor:sharpP}. For $m\ge2$
Chan and Pak \cite[Corollary~1.5]{CP3} proved that it is not in~$\shp$
unless the polynomial hierarchy collapses to its second level; such a
collapse is widely believed not to happen. So for $m\ge2$ no injection
with a polynomial-time test for its image is to be expected. For $m=1$
the question is open (Section~\ref{ss:open}).

For the cases of equality the answer also depends on~$m$, and there the
case $m=1$ is settled: Equality can be recognized in polynomial time for $m=0$
\cite[Theorem~15.3]{SvH} and for $m=1$ \cite[Theorem~1.4]{CP3}. For
$m\ge2$ this problem is not in the polynomial hierarchy unless the
hierarchy collapses to a finite level \cite[Theorem~1.3]{CP3}. So with
respect to equality, one fixed element behaves like none. We do not know
whether the same is true for the defect.

Here is why the switch, as we have defined it, does not apply when
$m\ge1$. The letter~$z_1$ is in the columns $\ell_1+1$ and~$\ell_1$ of the
padded rows $\blank\Wa$ and~$\Wb\blank$, and it would have to be in the
columns $\ell_1$ and~$\ell_1+1$ of the rows $U\blank$ and~$\blank V$. So
it would have to exchange its two columns. A marked letter keeps its
columns instead. An unmarked letter does change rows, but for its new
columns Theorem~\ref{thm:switch}(d) gives only the bounds
$A'(z_1)\ge\ell_1$ and $B'(z_1)\le\ell_1+1$, and they need not be
equalities. Here is a small example. Let $P$ have the letters
$x,y,b,c,z$ and the single relation $x<y$, and take $k=2$, $\Wa=xybzc$,
and $\Wb=bcxzy$. The letter~$z$ is in position~$4$ of both words. The
switch marks~$y$, and $\Phi(\Wa,\Wb)=(bxycz,\,bxzyc)$: The letter~$z$ is
now in position~$5$ of the first word and in position~$3$ of the second.

This obstacle belongs to our way of padding the two words, with the
blanks at the two ends. For $m\ge2$ the theorem of Chan and Pak shows
that no other variant of the switch can be expected to work either. For
$m=1$ nothing of this kind is known.

\subsection{Values and subwords}\label{ss:ancestors}
The injection of Daykin, Daykin, and Paterson~\cite{DDP} acts on pairs of
order-preserving maps from~$P$ into a chain. It starts from~$x$ and
collects all elements that are forced, one by another, through order
relations that would otherwise be violated. On this closed set it
exchanges the two values (up to a shift), and elsewhere it changes
nothing. The cell transfer of Lam and Pylyavskyy \cite[Section~5]{LP}
treats pairs of tableaux in a similar way. For linear extensions this
does not work directly. A linear extension is a \emph{one-to-one} map
into a chain. If the values at a set of elements are exchanged between
two linear extensions, two elements may receive the same value, and the
result is no longer a word in which every letter occurs once.

The trial exchange avoids this by moving \emph{every} unmarked letter: A
whole subword changes rows, so each row keeps every letter exactly once.
The price is that the column of an unmarked letter after the exchange
depends on the set of marks. This is why the proof needs coordinates that
change with the marks, and why it needs the Persistence
Lemma~\ref{lem:persist}. In the constructions of~\cite{DDP} and~\cite{LP}
the values do not move, and the corresponding step is immediate.

\subsection{What remains unsatisfying}
The defect is the number of missed pairs, and
Section~\ref{sec:missed} describes these pairs without running the
switch. But the description is not as simple as one might wish.
Theorem~\ref{thm:missedintro} speaks about all sets~$F$, and the greedy
search for a certificate graph is the switch in another form
(Remark~\ref{rem:greedy}). We also have no formula for the defect, only
lower bounds that can be far from it
(Theorem~\ref{thm:bound}, Remarks~\ref{rem:mirror}
and~\ref{rem:far}). A description of the missed pairs that can be
counted would be a more satisfying combinatorial interpretation.

\needspace{4\baselineskip}
\subsection{Open questions}\label{ss:open}
\begin{enumerate}
\item Consider the generalized Stanley inequality with one further
element in a fixed position, the case $m=1$ of
Section~\ref{ss:generalized}. Is its defect $N_k^2-N_{k-1}N_{k+1}$
in~$\shp$? An injection of the kind of
Theorem~\ref{thm:main} that keeps one further letter in its position
would give a positive answer.
\item The inequality of Kahn and Saks generalizes Stanley's inequality:
The position of~$x$ is replaced by the distance between the positions of
two fixed elements (see the survey~\cite{CP2}). We do not know whether a
variant of the switch proves it, nor whether its defect is in~$\shp$.
\end{enumerate}

\section*{Statement on AI use}
The author posed the problem to GPT-6.3 Astra (OpenAI). It found the
switch, the results of Section~\ref{sec:missed}, and their proofs,
checked them by computer on small posets, and drafted a first version of
this paper. Claude Fable~5.2 (Anthropic) checked the proofs line by line,
checked the cited statements against their sources, wrote the exposition
in its present form, and drew the figures. It also tested the Switch
Lemma, Theorem~\ref{thm:main}, Theorem~\ref{thm:equality}, and the
results of Section~\ref{sec:missed} by computer for all posets with at
most six elements.
Further instances of Claude Fable~5.2 read the paper as independent
referees. Claude Fable~5.2 and Claude Opus~5.5 (Anthropic) formalized the
theorems, propositions, and lemmas of Sections~\ref{sec:switch}
to~\ref{sec:rank} in Lean, apart from the statements on running time.
The formalization and the programs for the tests and the figures are
available at \url{https://github.com/boonsuan/stanley}.

\end{document}